\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Multiplicity Bounds and Extremal Constructions for Elliptic Integral Series and Hasse Coefficient Independence},
  pdfauthor={Chi-Hsien Hsieh}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Fbar}{\overline{\mathbb{F}}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Prim}{Prim}
\DeclareMathOperator{\content}{content}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\num}{num}

\title[Elliptic Integral Series and Hasse Coefficient Independence]{Multiplicity Bounds and Extremal Constructions for Elliptic Integral Series and Hasse Coefficient Independence}

\author{Chi-Hsien Hsieh}
\address{Independent Researcher, Taiwan}

\begin{document}

\begin{abstract}
For a prime $p > 3$ and $h = (p-1)/2$, let $F_i(x) = x^3 + a_i x + b_i$ ($1 \le i \le t$) be smooth short Weierstrass cubics defining distinct elliptic curves over a field of characteristic $p$. We study the minimal window length $L$ at which the leading coefficients $[x^{p-1-k}]F_i(x)^h$ ($0 \le k < L$) become linearly independent, together with the universal elliptic integral (EI) Laurent series $g_{i,m}(x)$ ($m \in \{0,1\}$) satisfying $2F_i g_{i,m}' + F_i' g_{i,m} = x^m$ that govern these coefficients across the safe window $L \le h+1$. We establish five main results. First, in characteristic $0$, the $2t$ series $g_{i,m}$ are algebraically independent over $K(x)(\sqrt{F_1},\dots,\sqrt{F_t})$, and a single inhomogeneous-column polynomial encoding yields the sufficient bound $L_{\mathrm{EI}} \le 2t^2 - t + 1$ in characteristic $0$ and for all $p > 3$ with $p \ge 4t^2 - 2t + 1$. Second, on the two-axis orbit family $\mathcal{S}_n$ ($t = n+3 \ge 4$), we prove via an explicit infinite-product positive measure and signed Gaussian quadrature that the exact geometric worst-case EI window length is $6t - 13$. Third, restricting to Hasse-compatible directions over infinitely many primes $p \equiv 1 \pmod{12}$ yields short Weierstrass lower bounds $6t - 17$ (odd $t$) and $6t - 20$ (even $t$), establishing an asymptotic linear lower constant $C \ge 6$ and witnessed explicitly at $p = 1213$, $t = 9$ with minimal length at least $37$. Fourth, for $t = 3$, complete symbolic elimination proves that the exact geometric EI length is $11$ in characteristic $0$ and for every prime $p \ge 23$ except the unique prime $p = 1709$ (where it is $12$), while Hasse-direction incompatibility keeps short Weierstrass length $11$ sufficient even at $p = 1709$. Fifth, an elimination-ideal transfer theorem characterizes bad primes for fixed $(t,L)$ and proves $\limsup_{p\to\infty} L^*_{\mathrm{EI}}(\F_p, t) = L^*_{\mathrm{EI}}(\Qbar, t)$. All finite-field witnesses, symbolic identities, and arithmetic bounds are backed by independent pure-Python certificates and partial Lean~4 formalization.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $p > 3$ be a prime and set $h = (p-1)/2$. For a smooth short Weierstrass cubic
\[
  F_{a,b}(x) = x^3 + a x + b, \qquad \Delta(a,b) = 4a^3 + 27b^2 \neq 0,
\]
the polynomial $F_{a,b}(x)^h$ carries classical arithmetic information about the elliptic curve $E_{a,b}: y^2 = F_{a,b}(x)$ over $\F_p$; in particular, its coefficient $u_0(a,b) = [x^{p-1}]F_{a,b}(x)^h$ is the Hasse invariant of $E_{a,b}$ \cite{silverman2009}. More generally, consider the descending coefficient sequence
\[
  u_j(a,b) = [x^{p-1-j}] F_{a,b}(x)^h \in \F_p, \qquad 0 \le j \le h.
\]
Given $t \ge 1$ pairwise distinct smooth parameter pairs $(a_1,b_1), \dots, (a_t,b_t)$, let $U_L$ be the $t \times L$ matrix with entries $u_j(a_i,b_i)$ ($0 \le j < L$). A natural algebraic question is: what is the minimal window length $L$ that guarantees $\rank(U_L) = t$ uniformly over all $t$-tuples of distinct smooth curves? We denote this worst-case short Weierstrass (SW) window length over $\F_p$ by $L^*_{\mathrm{SW}}(\F_p, t)$, restricting attention to the \emph{safe window} $L \le h+1$ where the governing three-term recurrence suffers no characteristic-$p$ resonance.

\subsection{The universal elliptic integral model}
Within the safe window $0 \le j \le h$, every sequence $(u_j(a,b))_{j=0}^h$ lies in a universal two-dimensional subspace spanned by two formal Laurent series $g_1(x), g_0(x)$ whose coefficients $c_j^{(1)}(a,b)$ and $c_j^{(0)}(a,b)$ are weighted homogeneous polynomials in $\Q[a,b]$ independent of $p$ (Proposition~\ref{prop:R1}). Explicitly, $g_m(x) = \sum_{j \ge 0} c_j^{(m)} x^{-1-j}$ ($m \in \{0,1\}$) is the unique formal solution in $x^{-1}\Q[[x^{-1}]]$ to the inhomogeneous first-order linear differential equation
\[
  L_F(g_m) := 2F g_m' + F' g_m = x^m, \qquad g_m = \frac{1}{2\sqrt{F}} \Prim_0\!\left(\frac{x^m}{\sqrt{F}}\right).
\]
Stacking the $2t$ coefficient rows $(c_j^{(1)}(a_i,b_i))_{j=0}^{L-1}$ and $(c_j^{(0)}(a_i,b_i))_{j=0}^{L-1}$ defines the $2t \times L$ elliptic integral (EI) matrix $M_L$. Because each SW row is a nonzero linear combination $u_0 c^{(1)} - u_1 c^{(0)}$ of the corresponding pair of EI rows, full row rank of $M_L$ implies full row rank of $U_L$. Conversely, constructing a linear dependence in $U_L$ requires a vector in the left kernel of $M_L$ whose $i$-th pair $(\alpha_i, \beta_i)$ is compatible with the Hasse direction $(u_{0,i}, -u_{1,i})$, namely $\alpha_i u_{1,i} + \beta_i u_{0,i} = 0$.

\subsection{Summary of main results}
We denote by $L^*_{\mathrm{EI}}(K, t)$ the minimal $L$ such that $\rank(M_L) = 2t$ for all $t$-tuples of pairwise distinct smooth cubics over a field $K$ (with $L \le h+1$ when $\operatorname{char} K = p > 3$). Our five main results establish both the general multiplicity upper bound and sharp linear lower bounds with exact geometric classifications.

\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Algebraic independence and general quadratic upper bound (Theorems~\ref{thm:M3a} and~\ref{thm:M3b}).} Over any field $K$ of characteristic $0$, the $2t$ series $g_{1,1}, g_{1,0}, \dots, g_{t,1}, g_{t,0}$ are algebraically independent over $M = K(x)(\sqrt{F_1},\dots,\sqrt{F_t})$. Moreover, a single inhomogeneous-column determinant $P_{\alpha,\beta} = (\prod_{i=1}^t F_i^t) D$ encodes all $2t$ coefficients injectively, yielding the exact characteristic-$0$ identity
  \[
    \deg P_{\alpha,\beta} + \ord_\infty \Psi = 3t^2 - \frac{t(t+1)}{2} - \sum_{i=1}^t w_i \le 2t^2 - t + 1,
  \]
  and proving directly via finite jets that $L^*_{\mathrm{EI}}(\Fbar_p, t) \le 2t^2 - t + 1$ for every prime $p > 3$ with $p \ge 4t^2 - 2t + 1$.

  \item \textbf{Exact extremal bound on the two-axis orbit family $\mathcal{S}_n$ (Theorem~\ref{thm:M1}).} Consider the two-axis orbit family $\mathcal{S}_n$ ($t = n+3 \ge 4$) consisting of a single cube-root-of-unity orbit $(-\zeta^i, 0)$ ($i=0,1,2$) on the $b=0$ axis together with $n$ distinct smooth points $(0, b_1), \dots, (0, b_n)$ on the $a=0$ axis. Using a Mellin infinite-product positive measure on $[0,1]$, dual Hankel matrix positivity, and signed Gaussian quadrature, we prove that the exact geometric worst-case EI window length on $\mathcal{S}_n$ in characteristic $0$ is $6t - 13$ (and this value transfers to all sufficiently large primes).

  \item \textbf{Hasse-compatible lower bounds for short Weierstrass windows (Theorem~\ref{thm:M2}).} Restricting to symmetric positive-measure Gaussian quadrature on $\mathcal{S}_n$ over primes $p \equiv 1 \pmod{12}$ where $u_1 = 0$ and $u_0 \neq 0$ on both axes, we construct for each fixed $t \ge 4$ infinitely many primes $p \equiv 1 \pmod{12}$ such that
  \[
    L^*_{\mathrm{SW}}(\F_p, t) \ge \begin{cases} 6t - 17 & \text{if } t \text{ is odd } (n \text{ even}), \\ 6t - 20 & \text{if } t \text{ is even } (n \text{ odd}). \end{cases}
  \]
  In particular, any universal linear upper bound $L^*_{\mathrm{SW}}(\F_p, t) \le C t + O(1)$ must satisfy $C \ge 6$, refuting earlier heuristics near $3t$ or $4t$. At $p = 1213$ ($h = 606$, $t = 9$), an explicit $9$-curve witness achieves vanishing for $0 \le k \le 35$ and nonzero coefficient $306 \pmod{1213}$ at $k = 36$, proving $L^*_{\mathrm{SW}}(\F_{1213}, 9) \ge 37$.

  \item \textbf{Complete three-point classification (Theorem~\ref{thm:M4}).} For $t = 3$, symbolic elimination in the zero-dimensional coordinate algebra of three non-collinear points proves that $L^*_{\mathrm{EI}}(\Qbar, 3) = 11$, and that for every prime $p \ge 23$,
  \[
    L^*_{\mathrm{EI}}(\Fbar_p, 3) = \begin{cases} 12 & \text{if } p = 1709, \\ 11 & \text{if } p \ge 23,\; p \neq 1709. \end{cases}
  \]
  At the unique exceptional prime $p = 1709$, the unique geometric rank-drop configuration at $L = 11$ fails all three Hasse-direction compatibility tests, so $L^*_{\mathrm{SW}}(\F_p, 3) \le 11$ remains valid for every $p \ge 23$, including $p = 1709$.

  \item \textbf{Positive-characteristic transfer and bad primes (Theorem~\ref{thm:M5}).} For any fixed $(t,L)$, the ideal $I = I_{2t}(M_L) + (wG(z)-1)$ over $S = \Z[1/D_L]$ intersects $S$ in a principal ideal $(d)$ that detects geometric characteristic-$0$ full rank ($d > 0$) and characterizes all bad primes ($p \mid d$). Combined with an elementary prime-divisor reduction argument, this shows equivalence of geometric characteristic-$0$, large-$p$ geometric, and large-$p$ base-field full rank, yielding $\limsup_{p\to\infty} L^*_{\mathrm{EI}}(\F_p, t) = L^*_{\mathrm{EI}}(\Qbar, t)$.
\end{enumerate}

\subsection{Scope, non-claims, and organization}
We emphasize two strict boundaries of this work. First, the gap between our linear lower bound $6t - 17$ (Theorem~\ref{thm:M2}) and our quadratic upper bound $2t^2 - t + 1$ (Theorem~\ref{thm:M3b}) remains completely open; we do not prove a general linear or subquadratic upper bound for arbitrary $t$-tuples. Second, although the study of polynomial coefficient independence for families of elliptic curves is adjacent to arithmetic geometry, the results here concern purely algebraic invariants across distinct curves and carry no algorithmic or complexity-theoretic implications for the elliptic curve discrete logarithm problem (ECDLP) on a fixed curve.

Section~\ref{sec:related} situates our methods within differential algebra, moment theory, multiplicity estimates, and arithmetic geometry. Section~\ref{sec:prelim} establishes Proposition~\ref{prop:R1} and the affine-line benchmarks (Propositions~\ref{prop:S2} and~\ref{prop:S3}). Section~\ref{sec:ei} develops the universal EI series. Sections~\ref{sec:m3} through~\ref{sec:m5} present complete proofs of Theorems~\ref{thm:M3a}--\ref{thm:M5}. Section~\ref{sec:comp} documents independent computational verification and partial Lean~4 formalization. Section~\ref{sec:open} discusses mathematical barriers and open problems, and Section~\ref{sec:ai} provides our AI-assisted research disclosure. Appendix~\ref{app:z1} presents a counterexample and polynomial-quotient patch for an earlier differential-operator approach, and Appendix~\ref{app:tables} collects explicit polynomial coefficients and finite-field witness tables.

\section{Related Work and Mathematical Context}\label{sec:related}

Our proofs combine four classical mathematical frameworks in a setting specific to short Weierstrass elliptic curves and their Hasse polynomials. To separate established theory from the contributions of this paper, we briefly review each area.

\subsection{Elliptic curves and the Hasse invariant}
The Hasse invariant $u_0(a,b) = [x^{p-1}](x^3 + ax + b)^{(p-1)/2}$ and its role in characterizing supersingular elliptic curves over finite fields are classical \cite{silverman2009}. While the vanishing of $u_0$ has been extensively studied as a function of the Legendre or Weierstrass parameters, our focus is the joint linear independence of the descending coefficient rows $([x^{p-1-k}]F_i^h)_{0 \le k < L}$ across $t$ distinct smooth cubics, where the safe window $L \le h+1$ is governed by an inhomogeneous Picard--Fuchs-type first-order equation.

\subsection{Differential algebra and algebraic independence of antiderivatives}
In characteristic $0$, the algebraic independence of antiderivatives over a differential field is governed by Ostrowski's theorem and its modern extensions \cite{srinivasan2008}. Rather than invoking a general differential Galois criterion as a black box, Section~\ref{sec:m3} gives a self-contained proof of Theorem~\ref{thm:M3a} tailored to $M = K(x)(\sqrt{F_1},\dots,\sqrt{F_t})$ via pairwise distinct Galois sign characters $\chi_i$, which works even when distinct cubics share roots or satisfy multiplicative square-class relations.

\subsection{Multiplicity estimates and Wronskian-type bounds}
Bounding the order of vanishing of linear combinations of algebraic or special functions is a central theme in transcendence theory and algebraic complexity, including Shidlovsky-type multiplicity estimates \cite{fischler2018} and sum-of-square-roots degree bounds \cite{kayal2012}. Our polynomial encoding $P_{\alpha,\beta} = (\prod F_i^t) D$ in Theorem~\ref{thm:M3b} is structurally related to Wronskian methods, but uses a single inhomogeneous column to obtain an exact degree-plus-order identity in characteristic $0$ and a purely finite-jet non-degeneracy proof in positive characteristic without crossing the characteristic-$p$ resonance boundary $k = h+1$.

\subsection{Moment theory, positive measures, and Gaussian quadrature}
Completely monotonic gamma ratios and infinite products of rational functions have well-known Mellin representations in special-function theory \cite{karp2015,dlmf}, and the theory of orthogonal polynomials and Gaussian quadrature for positive measures is standard \cite{gautschi2004}. The novelty in Theorems~\ref{thm:M1} and~\ref{thm:M2} is the reduction of the two-axis orbit family $\mathcal{S}_n$ to a specific rational six-step ratio $R(z) = \frac{z^2(z^2-16)}{(z^2-9)(z^2-4)}$, the explicit construction of a signed measure $\nu = A\mu_+ + B\mu_-$ whose dual Hankel matrices $H, J$ cannot vanish simultaneously, and the transfer of symmetric Gaussian quadrature nodes to Hasse-compatible finite-field curves over primes $p \equiv 1 \pmod{12}$.

\subsection{Elimination ideals and positive-characteristic transfer}
Hilbert's Nullstellensatz \cite{stacks-project} and effective arithmetic Nullstellensatz estimates \cite{krick1999} provide the conceptual bridge between characteristic-$0$ generic non-vanishing and bad-prime ideals in $\Z[1/D_L]$. In Theorem~\ref{thm:M5}, we apply this framework to the maximal-minor ideal $I_{2t}(M_L)$ localized at the smooth-and-distinct open locus $G(z) \neq 0$, establishing an exact bad-prime ideal characterization for fixed $(t,L)$ and proving that the limsup of finite-field base-field EI thresholds equals the characteristic-$0$ geometric threshold.

\section{Notation and Preliminary Results}\label{sec:prelim}

Throughout the paper, a \emph{smooth short Weierstrass cubic} over a field $K$ of characteristic $\neq 2, 3$ is a polynomial $F(x) = x^3 + ax + b \in K[x]$ with discriminant $\Delta(a,b) = 4a^3 + 27b^2 \neq 0$ (up to the nonzero factor $-16$). We associate to $F$ the first-order linear differential operator
\[
  L_F(y) := 2F y' + F' y.
\]
For a prime $p > 3$, we set $h := (p-1)/2$. Given a smooth cubic $F(x) = x^3 + ax + b$ over a field $K$ of characteristic $p$, we define its descending Hasse-window coefficients by
\[
  u_j(a,b) := [x^{p-1-j}] F(x)^h, \qquad 0 \le j \le h.
\]
We also introduce the universal rational-coefficient sequences $(c_j^{(1)}(a,b))_{j \ge 0}$ and $(c_j^{(0)}(a,b))_{j \ge 0}$ defined recursively for $m \in \{0,1\}$ by $c_j^{(m)} = 0$ for $j < 0$ and
\begin{equation}\label{eq:ei-recurrence}
  (1 - 2j)\, c_j^{(m)} + (3 - 2j)\, a\, c_{j-2}^{(m)} + (4 - 2j)\, b\, c_{j-3}^{(m)} = \delta_{j,\, 1-m} \qquad (j \ge 0).
\end{equation}
Explicitly, $c_0^{(1)} = 1$, $c_1^{(1)} = 0$, $c_0^{(0)} = 0$, and $c_1^{(0)} = -1$. Whenever $0 \le j \le h$, we have $1 - 2j \not\equiv 0 \pmod{p}$, so $c_j^{(m)}(a,b)$ reduces cleanly modulo $p$. The recurrence first hits a zero denominator at $j = h + 1$, where $1 - 2(h+1) = -p \equiv 0 \pmod{p}$. We call $L \le h + 1$ the \emph{safe window}.

\subsection{Exact Hasse-to-EI reduction (Proposition R1)}

\begin{proposition}[Exact range of the Hasse--EI reduction, R1]\label{prop:R1}
Let $K$ be a field of characteristic $p > 3$, set $h = (p-1)/2$, and let $F(x) = x^3 + ax + b \in K[x]$ be smooth ($4a^3 + 27b^2 \neq 0$). Then:
\begin{enumerate}[label=(\alph*)]
  \item $(u_0(a,b), u_1(a,b)) \neq (0,0)$.
  \item For every $0 \le j \le h$,
  \begin{equation}\label{eq:R1-identity}
    u_j(a,b) = u_0(a,b)\, c_j^{(1)}(a,b) - u_1(a,b)\, c_j^{(0)}(a,b).
  \end{equation}
  \item For any $t$ smooth curves $(a_i, b_i)$ and any safe length $L \le h + 1$, full row rank of the $2t \times L$ EI matrix $M_L$ implies full row rank of the $t \times L$ SW matrix $U_L$. Conversely, a vector $(\alpha_1, \beta_1, \dots, \alpha_t, \beta_t)$ in the left kernel of $M_L$ induces a nontrivial linear dependence among the rows of $U_L$ if and only if
  \begin{equation}\label{eq:hasse-compat}
    \alpha_i u_{1,i} + \beta_i u_{0,i} = 0 \qquad (1 \le i \le t),
  \end{equation}
  and not all $(\alpha_i, \beta_i)$ vanish.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $F(x)^h = A(x) + x^p B(x)$ with $\deg A \le p-1$ and $\deg B \le h-1$ (since $\deg F^h = 3h = p + h - 1$). Because $2h + 1 = p \equiv 0 \pmod{p}$, we have
\[
  L_F(F^h) = 2F (h F^{h-1} F') + F' F^h = (2h+1) F^h F' = 0 \quad \text{in } K[x].
\]
Since $(x^p)' = 0$ in characteristic $p$, it follows that $L_F(x^p B) = x^p L_F(B)$, and therefore $x^p \mid L_F(A)$. Comparing the terms of degree $p+1$ and $p$ in $L_F(A) = 2(x^3+ax+b)A' + (3x^2+a)A$ using $A(x) = u_0 x^{p-1} + u_1 x^{p-2} + \cdots$, the coefficient of $x^{p+1}$ is $(2(p-1)+3)u_0 = u_0$ and the coefficient of $x^p$ is $(2(p-2)+3)u_1 = -u_1$. Since $\deg L_F(A) \le p+1$ and $x^p \mid L_F(A)$, we obtain the exact polynomial identity
\[
  L_F(A) = x^p (u_0 x - u_1).
\]

To prove (a), first observe that $A \neq 0$: because $F$ has only simple roots, $\ord_0(F) \le 1$, so $\ord_0(F^h) \le h < p$, which forces $F^h \not\equiv 0 \pmod{x^p}$ and hence $A \neq 0$. Suppose for contradiction that $u_0 = u_1 = 0$. Then $L_F(A) = 0$. Working over $\overline{K}$, let $\rho$ be any of the three distinct roots of $F$, and write $A(x) = (x-\rho)^s \widetilde{A}(x)$ with $\widetilde{A}(\rho) \neq 0$ and $s \ge 0$. Expanding $L_F(A) = 0$ at $x = \rho$ yields
\[
  (2s + 1) F'(\rho)\, \widetilde{A}(\rho)\, (x-\rho)^s + O\big((x-\rho)^{s+1}\big) = 0.
\]
Since $F'(\rho) \neq 0$, we must have $2s + 1 \equiv 0 \pmod{p}$, so $s \ge h$. As this holds at each of the three distinct roots of $F$, we obtain $\deg A \ge 3h = \frac{3(p-1)}{2} > p - 1$ for all $p > 3$, contradicting $\deg A \le p - 1$. Thus $(u_0, u_1) \neq (0,0)$.

For (b), let $y(x) = x^{-p} A(x) = \sum_{j=0}^{p-1} u_j x^{-1-j}$. Since $x^p$ is a differential constant, $L_F(y) = u_0 x - u_1$. Equating the coefficient of $x^{1-j}$ on both sides for $0 \le j \le h$ yields
\[
  (1-2j) u_j + (3-2j) a u_{j-2} + (4-2j) b u_{j-3} = u_0 \delta_{j,0} - u_1 \delta_{j,1}.
\]
Because $1 - 2j \not\equiv 0 \pmod{p}$ for $0 \le j \le h$, this recurrence uniquely determines $u_j$ from $(u_0, u_1)$, and by linearity with respect to \eqref{eq:ei-recurrence} we obtain \eqref{eq:R1-identity}.

For (c), by (a) and (b), the $i$-th row of $U_L$ is the nonzero linear combination $u_{0,i} c^{(1)}(a_i,b_i) - u_{1,i} c^{(0)}(a_i,b_i)$ of the two EI rows of curve $i$. Hence any nontrivial dependence $\sum_{i=1}^t \lambda_i u(a_i,b_i) = 0$ yields a nontrivial left-kernel vector $(\alpha_i, \beta_i) = (\lambda_i u_{0,i}, -\lambda_i u_{1,i})$ of $M_L$, proving that $\rank(M_L) = 2t \implies \rank(U_L) = t$. Conversely, a vector $(\alpha_i, \beta_i)_{i=1}^t$ has the form $(\lambda_i u_{0,i}, -\lambda_i u_{1,i})$ for scalars $\lambda_i \in K$ if and only if each $(\alpha_i, \beta_i)$ is proportional to $(u_{0,i}, -u_{1,i})$, which is equivalent to \eqref{eq:hasse-compat} because $(u_{0,i}, u_{1,i}) \neq (0,0)$.
\end{proof}

\subsection{Affine-line benchmarks (Propositions S2 and S3)}

We record two sharp structural benchmarks for curves lying on a single affine line in the $(a,b)$-plane; these also handle the collinear case of Theorem~\ref{thm:M4}.

\begin{proposition}[Constant-$a$ family, S2]\label{prop:S2}
Fix $a \in K$ ($\operatorname{char} K = 0$ or $p > 3$) and let $(a, b_1), \dots, (a, b_t)$ be $t$ distinct smooth points with $3t - 1 \le h + 1$ in characteristic $p$. Then the exact EI window length on this family is $3t - 1$: that is, $\rank(M_{3t-1}) = 2t$, while $\rank(M_{3t-2}) \le 2t - 1$. In particular, $L_{\mathrm{SW}} \le 3t - 1$ on any constant-$a$ family.
\end{proposition}

\begin{proof}
Viewing $c_j^{(1)}(a,b)$ and $c_j^{(0)}(a,b)$ as polynomials in $b$ (with $a$ fixed), the recurrence \eqref{eq:ei-recurrence} gives by induction on $j$:
\begin{itemize}
  \item $\deg_b c_{3j}^{(1)} = j$ with leading coefficient $\prod_{r=1}^j \frac{6r - 4}{1 - 6r} \neq 0$, while $\deg_b c_{3j}^{(0)} \le j - 1$;
  \item $\deg_b c_{3j+1}^{(0)} = j$ with leading coefficient $-\prod_{r=1}^j \frac{6r - 2}{-1 - 6r} \neq 0$, while $\deg_b c_{3j+1}^{(1)} \le j - 1$;
  \item $\deg_b c_{3j+2}^{(1)} \le j$ and $\deg_b c_{3j+2}^{(0)} \le j$.
\end{itemize}
In characteristic $p$, the numerators $6r-4, 6r-2$ and denominators $1-6r, -1-6r$ for $1 \le r \le t-1$ are all nonzero modulo $p$ provided $3t - 1 \le h + 1$ (since $6(t-1)+1 = 6t-5 = 2(3t-1)-3 < p$). Taking the $2t$ columns indexed by $3j$ and $3j+1$ for $0 \le j \le t-1$, reducing lower-degree $b$-terms via earlier columns produces a block-triangular matrix whose determinant is a nonzero scalar multiple of $\prod_{1 \le i < \ell \le t} (b_\ell - b_i)^2 \neq 0$. Thus $\rank(M_{3t-1}) = 2t$. Conversely, in the first $3t-2$ columns ($0 \le k \le 3t-3$), every column has $\deg_b c_k^{(0)} \le t - 2$, so the $t$ rows $c^{(0)}(a, b_i)$ span a subspace of dimension at most $t - 1$, forcing $\rank(M_{3t-2}) \le 2t - 1$.
\end{proof}

\begin{proposition}[Non-vertical affine lines, S3]\label{prop:S3}
Let $b = ma + c$ ($m, c \in K$) be any non-vertical affine line, and let $(a_1, b_1), \dots, (a_t, b_t)$ be $t$ distinct smooth points on this line, with $2t \le h + 1$ in characteristic $p > 3$. Then the exact EI window length is $2t$: $\rank(M_{2t}) = 2t$ (and hence $L_{\mathrm{SW}} \le 2t$). In particular, this holds on the constant-$b$ line ($m = 0$).
\end{proposition}

\begin{proof}
Assigning weights $\wt(a) = 2$ and $\wt(b) = 3$, the recurrence \eqref{eq:ei-recurrence} implies that $c_k^{(1)}(a,b)$ is weighted homogeneous of weight $k$ and $c_k^{(0)}(a,b)$ is weighted homogeneous of weight $k - 1$. Substituting $b = ma + c$, each monomial $a^r b^s$ of weight $2r + 3s = W$ has $a$-degree $r + s = (W - s)/2$, which is uniquely maximized at $s = 0$ (when $W$ is even) or $s = 1$ (when $W$ is odd). Consequently, as polynomials in $a$:
\begin{itemize}
  \item $c_{2j}^{(1)}$ has pure leading term $\left(\prod_{r=1}^j \frac{4r-3}{1-4r}\right) a^j$, while $\deg_a c_{2j}^{(0)} \le j - 1$;
  \item $c_{2j+1}^{(0)}$ has pure leading term $-\left(\prod_{r=1}^j \frac{4r-1}{-1-4r}\right) a^j$, while $\deg_a c_{2j+1}^{(1)} \le j$.
\end{itemize}
For $0 \le j \le t-1$, all numerators and denominators lie in $(-p, p) \setminus \{0\}$ whenever $2t \le h+1$. Column elimination over the first $2t$ columns reduces $\det M_{2t}$ to a nonzero scalar multiple of $\prod_{1 \le i < \ell \le t} (a_\ell - a_i)^2 \neq 0$. Since $2t$ rows require at least $2t$ columns for full rank, the exact EI length is $2t$.
\end{proof}

\section{Universal Elliptic Integral Series}\label{sec:ei}

We now formalize the characteristic-$0$ Laurent series underlying \eqref{eq:ei-recurrence}. Let $K$ be a field of characteristic $0$, and let $F(x) = x^3 + ax + b \in K[x]$ be smooth. Working in the field of Puiseux Laurent series $K((x^{-1/2}))$ with local parameter $x^{-1/2}$ at $\infty$, fix the branch
\[
  \sqrt{F(x)} = x^{3/2} (1 + a x^{-2} + b x^{-3})^{1/2} \in x^{3/2} K[[x^{-1}]].
\]
For $m \in \{0,1\}$, every term in the expansion of $x^m / \sqrt{F(x)}$ has a half-integer exponent $\lambda \in \Z + \frac{1}{2}$, so $\lambda + 1 \neq 0$ and there is no logarithmic term upon formal integration. Let $\Prim_0(x^m / \sqrt{F})$ denote the unique formal antiderivative in $K((x^{-1/2}))$ with zero constant term, obtained term-by-term via $x^\lambda \mapsto x^{\lambda+1}/(\lambda+1)$. (For $m=1$, the leading term is $2x^{1/2}$; this is a purely formal antiderivative and we never assign a convergent improper integral value at $\infty$.)

\begin{definition}[Universal EI series]\label{def:ei-series}
For $m \in \{0,1\}$, define
\[
  g_m(x) := \frac{1}{2\sqrt{F(x)}} \Prim_0\!\left(\frac{x^m}{\sqrt{F(x)}}\right) \in x^{-1} K[[x^{-1}]].
\]
\end{definition}

Replacing $\sqrt{F}$ by $-\sqrt{F}$ leaves $g_m(x)$ unchanged. Differentiating $2\sqrt{F}\, g_m = \Prim_0(x^m/\sqrt{F})$ yields
\[
  2\sqrt{F}\, g_m' + \frac{F'}{\sqrt{F}}\, g_m = \frac{x^m}{\sqrt{F}} \iff L_F(g_m) = 2F g_m' + F' g_m = x^m.
\]
Writing $g_m(x) = \sum_{j=0}^\infty c_j^{(m)} x^{-1-j}$, comparing coefficients of $x^{1-j}$ recovers \eqref{eq:ei-recurrence} identically. Moreover, the homogeneous solutions $C / \sqrt{F(x)}$ lie in $x^{-3/2} K[[x^{-1}]]$ and hence have zero intersection with $K((x^{-1}))$ unless $C = 0$. Therefore $g_m(x)$ is the unique formal solution in $K((x^{-1}))$ to $L_F(y) = x^m$.

Given $t$ distinct smooth cubics $F_i(x) = x^3 + a_i x + b_i$ ($1 \le i \le t$) and scalar weights $\alpha_i, \beta_i \in K$, we set $\ell_i(x) := \alpha_i x + \beta_i$, $y_i := \alpha_i g_{i,1} + \beta_i g_{i,0}$, and
\[
  \Psi(x) := \sum_{i=1}^t y_i(x) = \sum_{j=0}^\infty \left(\sum_{i=1}^t \big(\alpha_i c_j^{(1)}(a_i,b_i) + \beta_i c_j^{(0)}(a_i,b_i)\big)\right) x^{-1-j}.
\]
Thus $\ord_\infty \Psi = L + 1$ (meaning the leading term is a nonzero multiple of $x^{-1-L}$) holds if and only if the vector $(\alpha_1, \beta_1, \dots, \alpha_t, \beta_t)$ annihilates the first $L$ columns of $M_L$ and fails to annihilate column $L$ (indexed from $0$). In particular, $\rank(M_L) = 2t$ if and only if $\ord_\infty \Psi \le L$ for every nonzero weight vector $(\alpha, \beta) \in K^{2t}$.

\section{Algebraic Independence and General Multiplicity Bounds}\label{sec:m3}

In this section we prove Theorem~\ref{thm:M3a} (full algebraic independence of the $2t$ EI series in characteristic $0$) and Theorem~\ref{thm:M3b} (the general quadratic multiplicity bound $2t^2 - t + 1$ in characteristic $0$ and positive characteristic via a single inhomogeneous-column polynomial encoding).

\subsection{Characteristic-$0$ algebraic independence (Theorem M3a)}

We begin with two lemmas over an algebraically closed field $K$ of characteristic $0$.

\begin{lemma}[No rational antiderivative]\label{lem:no-rat-anti}
Let $F(x) = x^3 + ax + b \in K[x]$ be smooth ($\operatorname{char} K = 0$). If $R \in K(x)$ satisfies $L_F(R) = 2F R' + F' R = \alpha x + \beta$ for $\alpha, \beta \in K$, then $R = 0$ and $\alpha = \beta = 0$.
\end{lemma}

\begin{proof}
Suppose $R$ has a pole of order $s > 0$ at $\rho \in K$. If $F(\rho) \neq 0$, then $2F R'$ has a pole of order $s + 1$ at $\rho$ while $F' R$ has pole order at most $s$, impossible since $\alpha x + \beta$ is regular at $\rho$. If $F(\rho) = 0$, then since $F$ is smooth ($F'(\rho) \neq 0$), writing $R = c(x-\rho)^{-s} + O((x-\rho)^{-s+1})$ ($c \neq 0$) yields
\[
  2F R' + F' R = c(1 - 2s) F'(\rho) (x-\rho)^{-s} + O\big((x-\rho)^{-s+1}\big).
\]
Since $1 - 2s \neq 0$ in characteristic $0$, this pole cannot cancel. Hence $R \in K[x]$. If $R \neq 0$ has degree $d \ge 0$ and leading coefficient $c_d \neq 0$, then $2F R' + F' R$ has degree $d + 2 \ge 2$ with leading coefficient $(2d+3) c_d \neq 0$, contradicting $\deg(\alpha x + \beta) \le 1$. Thus $R = 0$, and consequently $\alpha = \beta = 0$.
\end{proof}

\begin{lemma}[Multi-square-root Galois projection]\label{lem:galois-proj}
Let $F_1, \dots, F_t \in K[x]$ be pairwise distinct monic smooth cubics ($\operatorname{char} K = 0$), and set $M = K(x)(\sqrt{F_1}, \dots, \sqrt{F_t})$. If $W \in M$ satisfies
\[
  W' = \sum_{i=1}^t \frac{\alpha_i x + \beta_i}{2\sqrt{F_i}} \qquad (\alpha_i, \beta_i \in K),
\]
then $\alpha_i = \beta_i = 0$ for all $1 \le i \le t$.
\end{lemma}

\begin{proof}
The extension $M / K(x)$ is finite Galois with elementary abelian $2$-group $G = \Gal(M/K(x))$. For each $i$, define the character $\chi_i : G \to \{\pm 1\}$ by $\sigma(\sqrt{F_i}) = \chi_i(\sigma) \sqrt{F_i}$. Because each $F_i$ is monic and squarefree of degree $3$, $F_i$ is not a square in $K(x)$, so $\chi_i \neq 1$. Moreover, for $i \neq j$, the root sets of $F_i$ and $F_j$ are distinct, so $F_i / F_j$ has odd valuation at some root $\rho \in K$ and is therefore not a square in $K(x)$; hence $\chi_i \neq \chi_j$. (This requires only pairwise distinctness, not $\F_2$-independence of the square classes; curves may share roots or satisfy multiplicative square-class relations.)

Fix $i$ and apply the idempotent projection $\pi_i = \frac{1}{|G|} \sum_{\sigma \in G} \chi_i(\sigma)\, \sigma$ to both sides of the equation. Since $\sigma$ commutes with differentiation on $M$ and $\frac{1}{|G|}\sum_{\sigma \in G} \chi_i(\sigma)\chi_j(\sigma) = \delta_{ij}$, we obtain
\[
  (\pi_i W)' = \frac{\alpha_i x + \beta_i}{2\sqrt{F_i}}.
\]
Because $\sigma(\pi_i W) = \chi_i(\sigma) \pi_i W$ for all $\sigma \in G$, the quotient $R_i := \pi_i W / \sqrt{F_i}$ is fixed by $G$ and therefore lies in $K(x)$. Differentiating $\pi_i W = \sqrt{F_i}\, R_i$ yields $L_{F_i}(R_i) = \alpha_i x + \beta_i$, so $\alpha_i = \beta_i = 0$ by Lemma~\ref{lem:no-rat-anti}.
\end{proof}

\begin{theorem}[Characteristic-$0$ algebraic independence, M3a]\label{thm:M3a}
Let $K$ be a field of characteristic $0$ and let $F_1, \dots, F_t \in K[x]$ be pairwise distinct monic smooth short Weierstrass cubics. Then the $2t$ formal series $g_{i,m}$ ($1 \le i \le t$, $m \in \{0,1\}$) are algebraically independent over $M = K(x)(\sqrt{F_1}, \dots, \sqrt{F_t})$.
\end{theorem}

\begin{proof}
Replacing $K$ by $\overline{K}$, set $z_{i,m} := \sqrt{F_i}\, g_{i,m}$, so $z'_{i,m} = x^m / (2\sqrt{F_i}) \in M$. Index the $2t$ pairs $(i,m)$ by $j \in \{1, \dots, 2t\}$ and extend differentiation to the polynomial ring $M[Z_1, \dots, Z_{2t}]$ by setting $D(Z_j) = z_j' \in M$. Suppose for contradiction that the evaluation kernel $\ker(M[Z_1,\dots,Z_{2t}] \to K((x^{-1/2})))$ sending $Z_j \mapsto z_j$ is nonzero. Equip the monomials in $Z_1, \dots, Z_{2t}$ with a total-degree-first monomial order (e.g., graded lexicographic order), and let $P \in M[Z_1,\dots,Z_{2t}]$ be a nonzero element of the kernel with minimal leading monomial, normalized to be monic (leading coefficient $1 \in M$).

Then $D(P)$ also lies in the kernel, and because the leading coefficient of $P$ is $1$ (with derivative $0$), every monomial appearing in $D(P)$ is strictly smaller than the leading monomial of $P$. By minimality of $P$, we must have $D(P) = 0$. Write $P = P_d + P_{d-1} + \cdots + P_0$ as a sum of homogeneous components in $Z_1, \dots, Z_{2t}$ with $d = \deg P \ge 1$ and $P_d \neq 0$. Looking at the homogeneous component of degree $d$ in $D(P) = 0$ shows that every coefficient of $P_d$ has zero derivative in $M$. Since $M$ embeds into $K((x^{-1/2}))$, whose field of constants is $K$, we have $P_d \in K[Z_1, \dots, Z_{2t}]$. Examining the degree-$(d-1)$ component of $D(P) = 0$ yields
\[
  D_{\mathrm{coeff}}(P_{d-1}) = -\sum_{j=1}^{2t} z_j'\, \frac{\partial P_d}{\partial Z_j},
\]
where $D_{\mathrm{coeff}}$ differentiates only the coefficients in $M$. Since $d \ge 1$ and $\operatorname{char} K = 0$, at least one partial derivative $\partial P_d / \partial Z_j$ is nonzero. Choosing a monomial $Z^\nu$ of degree $d - 1$ that appears with nonzero coefficient in some $\partial P_d / \partial Z_j$, and equating coefficients of $Z^\nu$ on both sides, gives an element $W \in M$ (the coefficient of $Z^\nu$ in $P_{d-1}$) such that $W' = \sum_{j=1}^{2t} c_j z_j'$ with constants $c_j \in K$ not all zero. This contradicts Lemma~\ref{lem:galois-proj}. Therefore $z_1, \dots, z_{2t}$ are algebraically independent over $M$. Multiplying each $z_{i,m}$ by $1/\sqrt{F_i} \in M^\times$ preserves algebraic independence over $M$, completing the proof.
\end{proof}

\subsection{Single inhomogeneous-column encoding and general bound (Theorem M3b)}

Fix $t \ge 1$ pairwise distinct smooth cubics $F_1, \dots, F_t$ over a field $K$ of characteristic $0$ or characteristic $p > 3$ with $h = (p-1)/2 \ge 2t^2 - t$ (equivalently, $p \ge 4t^2 - 2t + 1$). For any weight vector $(\alpha, \beta) \in K^{2t}$, set $\ell_i = \alpha_i x + \beta_i$, $r_i = -F_i'/(2F_i)$, and $s_i = \ell_i / (2F_i)$, so $y_i' = r_i y_i + s_i$. Define rational functions $A_{j,i} \in K(x)$ and $C_j \in K(x)$ recursively by
\begin{equation}\label{eq:AC-rec}
  A_{0,i} = 1, \quad A_{j+1,i} = A_{j,i}' + r_i A_{j,i}, \qquad
  C_0 = 0, \quad C_{j+1} = C_j' + \sum_{i=1}^t A_{j,i} s_i.
\end{equation}
Denoting the $j$-th row vector by $A_j = (A_{j,1}, \dots, A_{j,t})$, induction shows $\Psi^{(j)} = A_j y + C_j$ for all $j \ge 0$. Set $T := t(t+1)/2$, and define the $(t+1) \times (t+1)$ determinant and cleared encoding
\begin{equation}\label{eq:P-def}
  D := \det \big[ A_{j,i} \;\big|\; C_j \big]_{j=0}^{t}, \qquad
  P_{\alpha,\beta}(x) := \left(\prod_{i=1}^t F_i(x)^t\right) D(x).
\end{equation}
Notice that $P_{\alpha,\beta}$ is linear in the $2t$ weights $(\alpha_1, \beta_1, \dots, \alpha_t, \beta_t)$.

\begin{lemma}[Local pole cancellation at finite points]\label{lem:local-poles}
Under the standing characteristic hypothesis ($\operatorname{char} K = 0$ or $p \ge 4t^2 - 2t + 1$), $P_{\alpha,\beta}(x)$ is a polynomial in $K[x]$. Moreover, for each $1 \le i \le t$, multiplying the Cramer numerator obtained by replacing column $i$ of $[A_{j,\ell}]_{0 \le j < t}$ with $[C_j]_{0 \le j < t}$ by $\prod_{\ell=1}^t F_\ell^{t-1}$ also yields a polynomial in $K[x]$.
\end{lemma}

\begin{proof}
Work over $\overline{K}$ at any finite point $\rho \in \overline{K}$ with local parameter $z = x - \rho$. If $F_i(\rho) \neq 0$, then $A_{j,i}$ is regular at $\rho$ for all $j$. If $F_i(\rho) = 0$, then $r_i$ has a simple pole at $\rho$, so induction on \eqref{eq:AC-rec} gives $\ord_\rho(A_{j,i}) \ge -j$.

To control the inhomogeneous column $C_j$ without incurring extra pole order (even when $m \ge 2$ cubics share the root $\rho$), for every index $i$ with $F_i(\rho) = 0$ we solve inductively for a polynomial $v_i(z) = \sum_{k=0}^{t-1} v_{i,k} z^k$ satisfying $L_{F_i}(v_i) - \ell_i = O(z^t)$. At step $k \in \{0, \dots, t-1\}$, the coefficient of $z^k$ in $L_{F_i}(v_i)$ has pivot $(2k+1) F_i'(\rho)$, which is nonzero since $F_i$ is smooth and $2t - 1 < p$ in characteristic $p$. For indices $i$ with $F_i(\rho) \neq 0$, set $v_i := 0$.

Replacing the last column $C_j$ in $D$ by $E_j := C_j + \sum_{i=1}^t A_{j,i} v_i$ leaves $D$ unchanged. By \eqref{eq:AC-rec},
\[
  E_{j+1} = E_j' + \sum_{i=1}^t A_{j,i} \big(r_i v_i + s_i - v_i'\big)
  = E_j' + \sum_{i=1}^t A_{j,i}\, \frac{\ell_i - L_{F_i}(v_i)}{2 F_i}.
\]
For every $i$ with $F_i(\rho) = 0$, the fraction $(\ell_i - L_{F_i}(v_i))/(2F_i)$ is $O(z^{t-1})$ while $A_{j,i} = O(z^{-j})$; for $F_i(\rho) \neq 0$, the fraction is regular. By induction on $j$, $E_j$ is regular at $\rho$ for all $0 \le j \le t$. Since at most $m$ curves vanish at $\rho$ and column $i$ has pole order at most $t$ whenever $F_i(\rho) = 0$, we obtain $\ord_\rho(D) \ge -mt$, which is canceled by $\prod_{i=1}^t F_i^t$. Hence $P_{\alpha,\beta} \in K[x]$.

For the $t \times t$ Cramer numerator with column $i_0$ replaced by $(C_j)_{j=0}^{t-1}$, we write $C_j = E_j - A_{j,i_0} v_{i_0} - \sum_{\ell \neq i_0} A_{j,\ell} v_\ell$. The terms $\sum_{\ell \neq i_0} A_{j,\ell} v_\ell$ are eliminated by column operations using the remaining $t-1$ columns, leaving $E_j - A_{j,i_0} v_{i_0}$. Since $E_j$ is regular at $\rho$ and $v_{i_0}$ is regular at $\rho$, the pole order of column $i_0$ is at most $t - 1$ when $F_{i_0}(\rho) = 0$ (and $0$ otherwise). Thus multiplying by $\prod_{\ell=1}^t F_\ell^{t-1}$ clears all finite poles.
\end{proof}

\begin{lemma}[Vanishing order at infinity]\label{lem:inf-vanish}
For $q \ge 1$, set $S_q := q(q+1)/2 - 1$ for $q \ge 2$ and $S_1 := 0$. Any $q \times q$ minor of the homogeneous matrix $[A_{j,i}]_{0 \le j < q}$ (for any $q$ distinct columns) has vanishing order at $\infty$ at least $\frac{q(q-1)}{2} + S_q$. Moreover, $C_j = O(x^{-j-1})$ at $\infty$ for every $j \ge 0$.
\end{lemma}

\begin{proof}
Define the unit power series $u_i(x) = \sum_{k=0}^\infty d_{i,k} x^{-k}$ with $d_{i,0} = 1$, $d_{i,1} = 0$, solving $u_i(x)^2 (1 + a_i x^{-2} + b_i x^{-3}) = 1$ term-by-term (well-defined in characteristic $p > 2$ without dividing by factorials). Setting formally $f_i = x^{-3/2} u_i(x)$, we have $f_i'/f_i = r_i$, so $A_{j,i} = f_i^{(j)} / f_i$. Multiplying row $j$ by $x^j$ and column $i$ by the unit $u_i(x)$ multiplies the $(j,i)$ entry into
\[
  x^j u_i(x) A_{j,i} = x^{j + 3/2} f_i^{(j)} = \sum_{k=0}^\infty d_{i,k}\, (-3/2 - k)^{\underline{j}}\, x^{-k},
\]
where $(z)^{\underline{j}} = z(z-1)\cdots(z-j+1)$ is the falling factorial. Expanding the $q \times q$ determinant multilinearily in the summation indices $(k_1, \dots, k_q)$, any term with two equal indices $k_r = k_s$ has two proportional columns and vanishes. Because $d_{i,1} = 0$, no index may equal $1$, so the minimal sum of $q$ distinct indices from $\{0, 2, 3, 4, \dots\}$ is $0 + 2 + 3 + \cdots + q = S_q$ (and $0$ when $q=1$). Accounting for the row scaling factor $\prod_{j=0}^{q-1} x^j = x^{q(q-1)/2}$, the minor has order at $\infty$ at least $\frac{q(q-1)}{2} + S_q$. Finally, $s_i = O(x^{-2})$ and $A_{j,i} = O(x^{-j})$, so induction on \eqref{eq:AC-rec} yields $C_j = O(x^{-j-1})$.
\end{proof}

\begin{lemma}[Invertibility of the top $t \times t$ homogeneous submatrix]\label{lem:hom-inv}
Under the standing hypothesis ($\operatorname{char} K = 0$ or $p \ge 4t^2 - 2t + 1$), the $t \times t$ matrix $A^{(t)} = [A_{j,i}]_{0 \le j < t,\, 1 \le i \le t}$ is invertible over $K(x)$.
\end{lemma}

\begin{proof}
For $t = 1$, $A_{0,1} = 1$. Suppose $t \ge 2$ and $A^{(t)}$ is singular. Let $q < t$ be the smallest index such that row $A_q$ is a $K(x)$-linear combination of $A_0, \dots, A_{q-1}$. Differentiating via $A_{j+1} = A_j' + A_j \operatorname{diag}(r_1, \dots, r_t)$ shows that all subsequent rows $A_j$ ($j \ge q$) also lie in $\operatorname{span}_{K(x)}(A_0, \dots, A_{q-1})$. Choose $q$ linearly independent columns and one additional column, and let $I \subseteq \{1, \dots, t\}$ be a minimal linearly dependent subset of these columns, of size $s := |I| \le q + 1 \le t$. Restricted to $I$, the matrix has rank $s - 1$, and by the same row-differentiation argument its first $s - 1$ rows already have rank $s - 1$.

Let $W = (W_i)_{i \in I}$ be the right kernel vector of the $(s-1) \times s$ matrix $[A_{j,i}]_{0 \le j < s-1,\, i \in I}$ formed by its signed $(s-1) \times (s-1)$ cofactors. By minimality of $I$, every $W_i$ is nonzero. Differentiating $A_j W = 0$ ($0 \le j < s-1$) and using $A_{j+1} = A_j' + A_j \operatorname{diag}(r_i)$ shows that $W' - \operatorname{diag}(r_i) W$ also lies in the one-dimensional kernel $\operatorname{span}_{K(x)}(W)$. Hence for any two distinct $i, \ell \in I$,
\[
  \frac{(W_i / W_\ell)'}{W_i / W_\ell} = r_i - r_\ell = -\frac{F_i'}{2F_i} + \frac{F_\ell'}{2F_\ell}.
\]
Because $F_i \neq F_\ell$ are monic and squarefree, there exists a root $\rho \in \overline{K}$ belonging to exactly one of their root sets, at which the right-hand side has simple-pole residue $\pm 1/2$. In characteristic $0$, the logarithmic derivative of a rational function has only integer residues, a contradiction. In characteristic $p$, the valuation $v = \ord_\rho(W_i/W_\ell) \in \Z$ must satisfy $v \equiv \pm 1/2 \pmod{p}$, forcing $|v| \ge h$. However, multiplying each $W_i$ by $\prod_{m \in I} F_m^{s-2}$ clears all finite poles, producing polynomials $\widetilde{W}_i \in K[x]$ of degree at most
\[
  3s(s-2) - \frac{(s-1)(s-2)}{2} - S_{s-1} = 2s^2 - 4s
\]
by Lemma~\ref{lem:inf-vanish} (for $s = 2$, $2s^2 - 4s = 0$; for $s \ge 3$, $3s(s-2) - (s-1)(s-2)/2 - (s(s-1)/2 - 1) = 2s^2 - 4s$). Since $s \le t$ and $h \ge 2t^2 - t$, we have $2s^2 - 4s < h$, contradicting $|v| \ge h$. Therefore $A^{(t)}$ is invertible.
\end{proof}

\begin{theorem}[Polynomial encoding and general quadratic upper bound, M3b]\label{thm:M3b}
Let $F_1, \dots, F_t$ be pairwise distinct smooth short Weierstrass cubics over a field $K$.
\begin{enumerate}[label=(\alph*)]
  \item If $\operatorname{char} K = 0$, the linear map $(\alpha, \beta) \mapsto P_{\alpha,\beta} \in K[x]$ is injective. Performing constant column elimination on the unit series $(1 + a_i x^{-2} + b_i x^{-3})^{-1/2}$ yields strictly increasing leading exponents $0 = w_1 < w_2 < \cdots < w_t$ (with $w_2 \ge 2$ for $t \ge 2$), and for every nonzero $(\alpha, \beta) \in K^{2t}$,
  \begin{equation}\label{eq:exact-encoding}
    \deg P_{\alpha,\beta} + \ord_\infty \Psi = 3t^2 - \frac{t(t+1)}{2} - \sum_{i=1}^t w_i \le 2t^2 - t + 1.
  \end{equation}
  In particular, $L^*_{\mathrm{EI}}(K, t) \le 2t^2 - t + 1$.
  \item If $\operatorname{char} K = p > 3$ and $p \ge 4t^2 - 2t + 1$ (equivalently $h \ge 2t^2 - t$), then $(\alpha, \beta) \mapsto P_{\alpha,\beta}$ is injective and $L^*_{\mathrm{EI}}(K, t) \le 2t^2 - t + 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Injectivity of $D$.} Suppose $D = 0$. For $t = 1$, $D = C_1 = s_1 = \ell_1/(2F_1) = 0$ immediately forces $\ell_1 = 0$. Assume $t \ge 2$. By Lemma~\ref{lem:hom-inv}, the top $t \times t$ matrix $A^{(t)}$ is invertible, so there exists a unique rational vector $Y = (Y_1, \dots, Y_t)^\top \in K(x)^t$ solving $A_j Y + C_j = 0$ for $0 \le j < t$. Since $D = 0$, the $(t+1)$-st row also satisfies $A_t Y + C_t = 0$. Differentiating $A_j Y + C_j = 0$ for $0 \le j < t$ and subtracting $A_{j+1} Y + C_{j+1} = 0$ gives
\[
  A_j \big(Y' - \operatorname{diag}(r_i) Y - s\big) = 0 \qquad (0 \le j < t).
\]
Invertibility of $A^{(t)}$ forces $Y_i' = r_i Y_i + s_i$, i.e., $L_{F_i}(Y_i) = \ell_i$ for every $1 \le i \le t$.

In characteristic $0$, Lemma~\ref{lem:no-rat-anti} yields $Y_i = 0$ and $\ell_i = 0$. In characteristic $p \ge 4t^2 - 2t + 1$, write $Y_i = N_i / \Delta_0$ via Cramer's rule, clearing denominators by $\prod_{\ell=1}^t F_\ell^{t-1}$. By Lemmas~\ref{lem:local-poles} and~\ref{lem:inf-vanish}, $\Delta_0$ and $N_i$ are polynomials of degrees at most
\begin{align*}
  \deg \Delta_0 &\le 3t(t-1) - \frac{t(t-1)}{2} - S_t = 2t^2 - 3t + 1, \\
  \deg N_i &\le 3t(t-1) - \frac{t(t-1)}{2} - S_{t-1} - 1 = 2t^2 - 2t.
\end{align*}
If $Y_i$ has a pole of order $s > 0$ at an ordinary point $\rho$ ($F_i(\rho) \neq 0$), the leading term of $2F_i Y_i'$ must vanish, forcing $p \mid s$ and hence $s \ge p$. At a simple root $\rho$ of $F_i$, vanishing of the leading pole of $L_{F_i}(Y_i)$ requires $1 - 2s \equiv 0 \pmod{p}$, forcing $s \ge h + 1$. Both are impossible since $\deg \Delta_0 \le 2t^2 - 3t + 1 < h + 1 < p$. Thus $Y_i \in K[x]$. If $Y_i \neq 0$ has degree $d \ge 0$, then $L_{F_i}(Y_i) = \ell_i$ (degree $\le 1$) forces $2d + 3 \equiv 0 \pmod{p}$, so $d \ge h - 1$. Yet $\deg Y_i \le \deg N_i \le 2t^2 - 2t < h - 1$ for $h \ge 2t^2 - t$ and $t \ge 2$, a contradiction. Therefore $Y_i = 0$ and $\ell_i = 0$ for all $i$.

\emph{Step 2: Exact characteristic-$0$ identity.} For nonzero $(\alpha,\beta)$ in characteristic $0$, set $N := \ord_\infty \Psi \ge 1$ (finite by Theorem~\ref{thm:M3a} or Step 1). Replacing the last column $C_j$ of $D$ by $\Psi^{(j)} = A_j y + C_j$ leaves $D$ unchanged. By Lemma~\ref{lem:hom-inv}, the unit series $u_i(x)$ are $K$-linearly independent, so constant column operations transform them into series with strictly increasing leading orders $0 = w_1 < w_2 < \cdots < w_t$ (with $w_2 \ge 2$ when $t \ge 2$ because $d_{i,1} = 0$). Multiplying row $j$ by $x^j$ ($0 \le j \le t$) extracts a leading term proportional to the falling-factorial Vandermonde determinant at the $t + 1$ nodes $\{-3/2 - w_1, \dots, -3/2 - w_t, -N\}$, which are pairwise distinct because half-integers cannot equal integers. Hence $\ord_\infty D = T + \sum_{i=1}^t w_i + N$. Since $\deg(\prod F_i^t) = 3t^2$ and $\deg P_{\alpha,\beta} = 3t^2 - \ord_\infty D$, we obtain \eqref{eq:exact-encoding}. Because $\sum_{i=1}^t w_i \ge S_t = t(t+1)/2 - 1$ and $\deg P_{\alpha,\beta} \ge 0$, we get $N \le 3t^2 - T - S_t = 2t^2 - t + 1$, so $\ord_\infty \Psi \le 2t^2 - t + 1$ and $L^*_{\mathrm{EI}}(K, t) \le 2t^2 - t + 1$.

\emph{Step 3: Positive-characteristic finite-jet bound.} In characteristic $p \ge 4t^2 - 2t + 1$, set $L := 2t^2 - t + 1 \le h + 1$. Suppose for contradiction that a nonzero $(\alpha, \beta) \in K^{2t}$ annihilates the first $L$ columns of $M_L$. Let $y_i(x) = \sum_{j=0}^{L-1} (\alpha_i c_j^{(1)} + \beta_i c_j^{(0)}) x^{-1-j}$ be the truncated jet of length $L$, which is well-defined within the safe window. By \eqref{eq:ei-recurrence}, $L_{F_i}(y_i) - \ell_i = O(x^{1-L})$ at $\infty$, hence $y_i' - r_i y_i - s_i = O(x^{-L-2})$. Set $E_j := C_j + \sum_{i=1}^t A_{j,i} y_i$. By assumption on the first $L$ columns, $E_0 = \sum_{i=1}^t y_i = 0$. The recursion $E_{j+1} = E_j' + \sum_{i=1}^t A_{j,i}(r_i y_i + s_i - y_i')$ and $A_{j,i} = O(x^{-j})$ give by induction $E_j = O(x^{-L-1-j})$ for all $0 \le j \le t$. Expanding $D = \det[A_{j,i} \mid E_j]$ along the last column and applying Lemma~\ref{lem:inf-vanish} to the $t \times t$ cofactors yields
\[
  \ord_\infty D \ge \left(\frac{t(t-1)}{2} + S_t\right) + (L + 1 + t) = T + S_t + L + 1 = 3t^2 + 1.
\]
Hence $\deg P_{\alpha,\beta} = 3t^2 - \ord_\infty D \le -1$, forcing $P_{\alpha,\beta} = 0$, which contradicts Step 1. Thus $\rank(M_L) = 2t$.
\end{proof}

\section{Exact Extremal Constructions via Moment Theory}\label{sec:m1}

In this section we prove Theorem~\ref{thm:M1}, determining the exact geometric worst-case EI window length on the two-axis orbit family $\mathcal{S}_n$.

\begin{definition}[Two-axis orbit family $\mathcal{S}_n$]\label{def:Sn}
Let $K$ be a field of characteristic $0$ (or characteristic $p \equiv 1 \pmod{3}$) containing a primitive cube root of unity $\zeta$, and let $n \ge 1$ ($t = n + 3 \ge 4$). A configuration belongs to the \emph{two-axis orbit family} $\mathcal{S}_n$ if its $t$ smooth points consist of the cube-root-of-unity orbit
\[
  (-1, 0),\quad (-\zeta, 0),\quad (-\zeta^2, 0)
\]
on the $b = 0$ axis together with $n$ pairwise distinct nonzero points $(0, b_1), \dots, (0, b_n)$ on the $a = 0$ axis.
\end{definition}

\begin{theorem}[Exact extremal bound on $\mathcal{S}_n$, M1]\label{thm:M1}
Let $n \ge 1$ and $t = n + 3 \ge 4$. Over any field $K$ of characteristic $0$, every configuration in $\mathcal{S}_n$ satisfies $\rank(M_{6t-13}) = 2t$. Moreover, over $\Qbar$ (and hence over $\C$), there exists a configuration in $\mathcal{S}_n$ with $\rank(M_{6t-14}) = 2t - 1$. Thus the exact geometric worst-case EI window length on $\mathcal{S}_n$ is $6t - 13 = 6n + 5$.
\end{theorem}

We emphasize the explicit scope of Theorem~\ref{thm:M1}: it establishes the exact worst-case threshold on the orbit subfamily $\mathcal{S}_n$ ($3$ orbit points on $b = 0$ and $n = t - 3$ points on $a = 0$), rather than over arbitrary allocations $(k_a, k_b)$ on $\{ab = 0\}$.

\subsection{Residue-class separation and the six-step rational ratio}

Index the columns of $M_L$ by $k = 3j + r$ with $r \in \{0, 1, 2\}$ and $j \ge 0$. Denote the weights on the three orbit points $(-\zeta^i, 0)$ ($i = 0, 1, 2$) by $(\alpha_i, \beta_i)$, and apply the invertible $3 \times 3$ Vandermonde transforms
\[
  A_e := \sum_{i=0}^2 \alpha_i \zeta^{ie}, \qquad B_e := \sum_{i=0}^2 \beta_i \zeta^{ie} \qquad (e = 0, 1, 2).
\]
By the recurrence \eqref{eq:ei-recurrence}:
\begin{itemize}
  \item On $b = 0$, $c_k^{(1)}(a, 0)$ is supported only on even $k = 2\ell$ with $c_{2\ell}^{(1)}(-\zeta^i, 0) = \zeta^{i\ell} c_{2\ell}^{(1)}(-1, 0)$, and $c_k^{(0)}(a, 0)$ is supported only on odd $k = 2\ell + 1$ with $c_{2\ell+1}^{(0)}(-\zeta^i, 0) = \zeta^{i\ell} c_{2\ell+1}^{(0)}(-1, 0)$.
  \item On $a = 0$, $c_k^{(1)}(0, b)$ is supported only on $r = 0$ ($k = 3j$) and equals $\gamma_{0,j} b^j$, while $c_k^{(0)}(0, b)$ is supported only on $r = 1$ ($k = 3j + 1$) and equals $\gamma_{1,j} b^j$, where $\gamma_{r,j} := c_{3j+r}^{(1-r)}(0, 1) \neq 0$.
\end{itemize}
Consequently, the three residue classes $r = 0, 1, 2$ decouple completely into disjoint sets of linear parameters:
\begin{itemize}
  \item For $r = 2$, the $a = 0$ points contribute $0$. Columns $k = 2$ and $k = 5$ test $A_1$ and $B_2$ respectively with nonzero multipliers.
  \item For $r \in \{0, 1\}$, dividing column $3j + r$ by $\gamma_{r,j}$ transforms the linear combination into
  \begin{equation}\label{eq:m1-moment-comb}
    m_j + \sum_{i=1}^n w_i b_i^j,
  \end{equation}
  where the initial values $(m_0, m_1) = (U, V)$ and the source of the weights $w_i$ are:
  \begin{center}
  \begin{tabular}{cccccl}
  \toprule
  $r$ & $d$ & $U$ & $V$ & $w_i$ from $(0, b_i)$ \\
  \midrule
  $0$ & $5$ & $A_0$ & $\frac{3}{2} B_1$ & $g_1$-row \\
  $1$ & $7$ & $B_0$ & $\frac{5}{12} A_2$ & $g_0$-row \\
  \bottomrule
  \end{tabular}
  \end{center}
\end{itemize}
From $k$ to $k + 6$, the pure-$a$ sequence at $a = -1$ takes three steps of length $2$ (with three sign flips from $a = -1$), while the pure-$b$ sequence at $b = 1$ takes two steps of length $3$. Computing the exact ratio of their recurrence multipliers from \eqref{eq:ei-recurrence},
\[
  \frac{m_{j+2}}{m_j}
  = \left(\prod_{\ell \in \{2,4,6\}} \frac{2(k+\ell)-3}{2(k+\ell)-1}\right)
    \bigg/ \left(\prod_{\ell \in \{3,6\}} \frac{2(k+\ell)-4}{2(k+\ell)-1}\right)
  = \frac{(2k+5)^2\big((2k+5)^2 - 16\big)}{\big((2k+5)^2 - 9\big)\big((2k+5)^2 - 4\big)},
\]
where the factors $(2k+5)$ and $(2k+9)$ cancel cleanly with the sign flips. Substituting $z = 2k + 5 = d + 6j$ (with $d = 5$ for $r = 0$ and $d = 7$ for $r = 1$) gives the exact two-step moment recurrence
\begin{equation}\label{eq:R-def}
  m_{j+2} = R(d + 6j)\, m_j, \qquad R(z) := \frac{z^2(z^2 - 16)}{(z^2 - 9)(z^2 - 4)}.
\end{equation}

\subsection{Infinite-product positive measure on $[0,1]$}

\begin{lemma}[Positive-measure representation]\label{lem:pos-measure}
For each $d \in \{5, 7\}$, define
\[
  T_j := \prod_{\ell=0}^\infty R(d + 6j + 12\ell)^{-1} \qquad (j \ge 0).
\]
Then the product converges absolutely to a positive real number satisfying $T_{j+2}/T_j = R(d + 6j)$, and there exists a finite positive Borel measure $\mu$ supported on $[0, 1]$ such that $T_j = \int_0^1 y^j\, d\mu(y)$ for all $j \ge 0$ and $\mu(I) > 0$ for every nonempty open subinterval $I \subset (0, 1)$.
\end{lemma}

\begin{proof}
For $z \ge 5$, we have
\[
  R(z)^{-1} = \frac{(z^2 - 9)(z^2 - 4)}{z^2(z^2 - 16)}
  = 1 + \frac{3z^2 + 36}{z^2(z^2 - 16)}
  = 1 + (3z^{-2} + 36z^{-4}) \sum_{e=0}^\infty 16^e z^{-2e}.
\]
Since $R(z)^{-1} = 1 + O(z^{-2}) > 1$, the infinite product defining $T_j$ converges to a positive limit, and shifting $\ell \mapsto \ell + 1$ gives $T_{j+2}/T_j = R(d + 6j)$.

For any $c > 0$ and integer $q \ge 1$, the Mellin integral identity gives
\[
  (c + 6j)^{-q} = \int_0^1 y^j\, \frac{y^{c/6 - 1} (-\log y)^{q-1}}{6^q (q-1)!}\, dy.
\]
Setting $c_\ell = d + 12\ell \ge 5$, each factor $R(c_\ell + 6j)^{-1}$ is therefore the $j$-th moment of a positive Borel measure $\nu_\ell = \delta_1 + \varphi_\ell(y)\, dy$ on $[0, 1]$, where $\varphi_\ell(y) > 0$ everywhere on $(0, 1)$. For each $N \ge 0$, let $\mu_N$ be the multiplicative convolution (pushforward under $(y_0, \dots, y_N) \mapsto \prod_{\ell=0}^N y_\ell$) of $\nu_0, \dots, \nu_N$. Then $\int_0^1 y^j\, d\mu_N(y) = \prod_{\ell=0}^N R(c_\ell + 6j)^{-1}$. Because $\nu_{N+1} = \delta_1 + \varphi_{N+1}\, dy$ contains a unit point mass at $1$, we have $\mu_{N+1} \ge \mu_N$ setwise on $[0, 1]$, while the total mass $\mu_N([0, 1]) = \prod_{\ell=0}^N R(c_\ell)^{-1} \le T_0$ is uniformly bounded. Hence the monotone setwise limit $\mu := \lim_{N\to\infty} \mu_N$ is a finite positive Borel measure on $[0, 1]$ with $\int_0^1 y^j\, d\mu(y) = T_j$ by monotone convergence. Moreover, $\mu \ge \mu_0 = \delta_1 + \varphi_0(y)\, dy$, so $\mu(I) \ge \int_I \varphi_0(y)\, dy > 0$ for every nonempty open subinterval $I \subset (0, 1)$.
\end{proof}

Let $\mu_+ := \mu$ and let $\mu_-$ be the pushforward of $\mu$ under $y \mapsto -y$, supported on $[-1, 0]$. For any $U, V \in \C$, solving $U = (A + B) T_0$ and $V = (A - B) T_1$ uniquely determines $A, B \in \C$ such that the signed (or complex) measure $\nu := A \mu_+ + B \mu_-$ satisfies
\[
  m_j = \int_{-1}^1 y^j\, d\nu(y) \qquad (j \ge 0).
\]

\subsection{Dual Hankel upper bound}

Consider the two $(n+1) \times (n+1)$ Hankel matrices
\[
  H := (m_{i+j})_{0 \le i,j \le n}, \qquad J := (m_{i+j+1})_{0 \le i,j \le n}.
\]

\begin{lemma}[Non-simultaneous singularity of $H$ and $J$]\label{lem:dual-hankel}
If $(U, V) \neq (0, 0)$, then $\det H$ and $\det J$ cannot both vanish.
\end{lemma}

\begin{proof}
Write $H = A H_+ + B H_-$, where $H_\pm = (\int y^{i+j}\, d\mu_\pm(y))_{0 \le i,j \le n}$. Because $\mu_+$ and $\mu_-$ have strictly positive mass on every open subinterval of $(0, 1)$ and $(-1, 0)$ respectively, for every nonzero vector $q \in \C^{n+1}$ (representing a nonzero polynomial $q(y)$ of degree $\le n$),
\[
  q^* H_\pm q = \int |q(y)|^2\, d\mu_\pm(y) > 0,
\]
so $H_+$ and $H_-$ are real symmetric positive definite. Suppose $Hq = 0$ for some nonzero $q \in \C^{n+1}$. Then $A (q^* H_+ q) + B (q^* H_- q) = 0$. Since $(A, B) \neq (0, 0)$, both $A$ and $B$ are nonzero and $\lambda := -B/A = (q^* H_+ q)/(q^* H_- q) > 0$ is a positive real number. Rescaling by $1/A$, we may assume $\nu = \mu_+ - \lambda \mu_-$ with $\lambda > 0$. Then the measure $d\sigma(y) := y\, d\nu(y)$ is strictly positive on both $(0, 1)$ and $(-1, 0)$ (since $y > 0$ on $(0,1)$ and $y < 0$ on $(-1,0)$ cancels $-\lambda$). Therefore, for every nonzero $p \in \C^{n+1}$,
\[
  p^* J p = \int_{-1}^1 |p(y)|^2\, y\, d\nu(y) = \int_{-1}^1 |p(y)|^2\, d\sigma(y) > 0,
\]
so $J$ is positive definite and $\det J \neq 0$.
\end{proof}

\begin{proof}[Proof of upper bound in Theorem~\ref{thm:M1}]
Suppose a configuration in $\mathcal{S}_n$ over $\C$ has a nontrivial left-kernel vector of $M_L$. If $A_1 \neq 0$ or $B_2 \neq 0$, then column $k = 2$ or $k = 5$ is nonzero, so $L \le 5 < 6n + 5$. Otherwise, at least one of the channels $r \in \{0, 1\}$ has nonzero parameters $(U, V, w_1, \dots, w_n)$. If $(U, V) = (0, 0)$, then $\sum_{i=1}^n w_i b_i^j = 0$ for $0 \le j < n$ forces $w_i = 0$ by the Vandermonde determinant on distinct $b_i$, so the first nonzero index is at most $j = n - 1$. If $(U, V) \neq (0, 0)$ and \eqref{eq:m1-moment-comb} vanishes for $0 \le j \le 2n + 1$, then $m_j = -\sum_{i=1}^n w_i b_i^j$ for $0 \le j \le 2n + 1$. Consequently, both $H$ and $J$ are sums of $n$ rank-$1$ matrices, forcing $\rank(H) \le n$ and $\rank(J) \le n$, contradicting Lemma~\ref{lem:dual-hankel}. Thus the first nonzero index in channel $r$ is at most $j = 2n + 1$, corresponding to column $k = 3(2n+1) + r \le 6n + 4$. Hence $\ord_\infty \Psi \le 6n + 5 = 6t - 13$, proving $\rank(M_{6t-13}) = 2t$ over $\C$. For an arbitrary field $K$ of characteristic $0$, the finitely many coordinates of any counterexample generate a finitely generated $\Q$-subalgebra that embeds into $\C$, yielding the same upper bound.
\end{proof}

\subsection{Signed Gaussian quadrature and attainment of $6t - 13$}

\begin{proof}[Proof of lower bound and algebraicity in Theorem~\ref{thm:M1}]
Fix channel $r = 1$ ($d = 7$). Because $H_+$ and $H_-$ are real symmetric positive definite, the matrix $H_-^{-1/2} H_+ H_-^{-1/2}$ has a positive real eigenvalue $\lambda > 0$. Setting $\nu = \mu_+ - \lambda \mu_-$, the matrix $H = H_+ - \lambda H_-$ is singular while $d\sigma(y) = y\, d\nu(y)$ is a positive measure on $[-1, 1]$ with positive mass on every open subinterval of $(-1, 0) \cup (0, 1)$.

Let $q(y)$ be a nonzero real polynomial of degree $\le n$ corresponding to a real kernel vector of $H$. Then
\begin{equation}\label{eq:q-orth}
  \int_{-1}^1 q(y) f(y)\, d\nu(y) = 0 \qquad \text{for all } \deg f \le n.
\end{equation}
In particular, taking $f(y) = y g(y)$ with $\deg g \le n - 1$ shows that $q$ is orthogonal with respect to the positive measure $\sigma$ to all polynomials of degree $\le n - 1$. If $\deg q < n$, taking $g = q$ gives $\int q^2\, d\sigma = 0$, impossible. Hence $\deg q = n$, and we normalize $q$ to be monic. By the standard sign-change argument for orthogonal polynomials of a positive measure \cite{gautschi2004}, $q$ has $n$ distinct real roots $b_1, \dots, b_n \in (-1, 1)$. Moreover, $0$ cannot be a root of $q$: if $q(y) = y f(y)$ with $\deg f = n - 1$, then \eqref{eq:q-orth} gives $0 = \int q(y) f(y)\, d\nu(y) = \int f(y)^2\, d\sigma(y) > 0$, a contradiction. Thus $b_1, \dots, b_n$ are pairwise distinct and nonzero, defining smooth curves $(0, b_i)$.

Let $\ell_i(y)$ ($1 \le i \le n$) be the Lagrange interpolation basis at $b_1, \dots, b_n$, and set $\lambda_i := \int_{-1}^1 \ell_i(y)\, d\nu(y)$. For any polynomial $f$ of degree $\le 2n$, polynomial division $f = q h + \tilde{r}$ ($\deg h \le n$, $\deg \tilde{r} < n$) combined with \eqref{eq:q-orth} yields the signed Gaussian quadrature formula
\[
  \int_{-1}^1 f(y)\, d\nu(y) = \int_{-1}^1 \tilde{r}(y)\, d\nu(y) = \sum_{i=1}^n \lambda_i f(b_i) \qquad (\deg f \le 2n).
\]
Setting $w_i := -\lambda_i$ makes $m_j + \sum_{i=1}^n w_i b_i^j = 0$ for $0 \le j \le 2n$. At $j = 2n + 1$, applying the quadrature error to $y q(y)^2$ (which vanishes at every $b_i$) gives
\[
  m_{2n+1} + \sum_{i=1}^n w_i b_i^{2n+1} = \int_{-1}^1 y q(y)^2\, d\nu(y) = \int_{-1}^1 q(y)^2\, d\sigma(y) > 0,
\]
and applying the exact quadrature identity to $f(y) = y \ell_i(y)^2$ (degree $2n - 1 \le 2n$) gives $b_i \lambda_i = \int \ell_i(y)^2\, d\sigma(y) > 0$, so every weight $w_i$ is nonzero. Setting all parameters of the $r = 0$ and $r = 2$ channels to zero and inverting the $3 \times 3$ Vandermonde transform yields a nonzero weight vector with vanishing columns $k = 0, \dots, 6n + 3$ and nonzero column $k = 6n + 4$, hence $\ord_\infty \Psi = 6n + 5 = 6t - 13$ and $\rank(M_{6t-14}) = 2t - 1$.

Finally, to see that the extremal configuration exists over $\Qbar$, note that the entries of $H(U, V)$ are $\Q$-linear forms in $(U, V)$, and $\det H(U, V)$ is a nonzero homogeneous polynomial in $\Q[U, V]$ (since $H$ is positive definite at $A = B = 1$). Every projective root $[U : V]$ of $\det H = 0$ has algebraic coordinates, and at any real root constructed above, $\dim \ker H = 1$ (otherwise eliminating the leading coefficient would produce a kernel polynomial of degree $< n$, contradicting $\deg q = n$). Thus the monic polynomial $q$ has coefficients in $\Qbar$, and its roots $b_i$ and Lagrange weights $w_i$ all lie in $\Qbar$.
\end{proof}

\section{Hasse-Compatible Lower Bounds}\label{sec:m2}

Theorem~\ref{thm:M1} uses arbitrary weights in the EI matrix $M_L$. To obtain lower bounds for the short Weierstrass matrix $U_L$, the left-kernel vector must satisfy the Hasse-direction compatibility condition \eqref{eq:hasse-compat} of Proposition~\ref{prop:R1}. We now construct Hasse-compatible extremal families on $\mathcal{S}_n$ over infinitely many primes $p \equiv 1 \pmod{12}$.

\begin{theorem}[Hasse-compatible SW lower bounds, M2]\label{thm:M2}
Fix $n \ge 1$ and set $t = n + 3 \ge 4$. Then there exist infinitely many primes $p \equiv 1 \pmod{12}$ such that
\[
  L^*_{\mathrm{SW}}(\F_p, t) \ge \begin{cases}
    6t - 17 = 6n + 1 & \text{if } n \text{ is even } (t \text{ odd}), \\
    6t - 20 = 6n - 2 & \text{if } n \text{ is odd } (t \text{ even}).
  \end{cases}
\]
Consequently, any universal linear upper bound of the form $L^*_{\mathrm{SW}}(\F_p, t) \le C t + O(1)$ (valid for all sufficiently large primes $p$ depending on $t$) must satisfy $C \ge 6$.
\end{theorem}

\subsection{Hasse-direction alignment when $p \equiv 1 \pmod{12}$}

Let $p \equiv 1 \pmod{12}$ be prime and $h = (p-1)/2$. Then $6 \mid h$ (so $2 \mid h$ and $3 \mid h$).
\begin{itemize}
  \item On $a = 0$, $F(x)^h = (x^3 + b)^h = \sum_{r=0}^h \binom{h}{r} b^{h-r} x^{3r}$ contains only powers of $x$ divisible by $3$. Since $p - 1 = 2h \equiv 0 \pmod{3}$ and $p - 2 \equiv 2 \pmod{3}$, we have $u_1(0, b) = 0$ and $u_0(0, b) = \binom{h}{2h/3} b^{h/3} \neq 0$ (because $0 < 2h/3 < h < p$).
  \item On $b = 0$, $F(x)^h = x^h (x^2 + a)^h = \sum_{r=0}^h \binom{h}{r} a^{h-r} x^{h + 2r}$ contains only even powers of $x$ (since $h$ is even). Because $p - 1$ is even and $p - 2$ is odd, we have $u_1(a, 0) = 0$ and $u_0(a, 0) = \binom{h}{h/2} a^{h/2} \neq 0$.
\end{itemize}
Hence, on both coordinate axes over $\F_p$ ($p \equiv 1 \pmod{12}$), every smooth curve satisfies $u_1 = 0$ and $u_0 \neq 0$. By Proposition~\ref{prop:R1}(c), a left-kernel vector of $M_L$ is Hasse-compatible if and only if $\beta_i = 0$ for all $1 \le i \le t$, i.e., it uses only the $g_1$-rows (rescaling each weight by $1/u_{0,i}$ yields the exact SW weights).

\subsection{Symmetric positive-measure quadrature}

In the notation of Section~\ref{sec:m1}, setting $\beta_i = 0$ for all curves and giving the three orbit points $(-\zeta^i, 0)$ equal weights $\alpha_i = 1/3$ yields $A_0 = 1$, $A_1 = A_2 = 0$, and $B_0 = B_1 = B_2 = 0$. Channels $r = 1$ and $r = 2$ vanish identically, and channel $r = 0$ ($d = 5$) has $U = 1$, $V = 0$, giving the rational moment sequence
\[
  m_0 = 1, \quad m_1 = 0, \quad m_{j+2} = R(5 + 6j)\, m_j \qquad \Big(m_2 = \frac{75}{112}\Big).
\]
This is the moment sequence of the symmetric positive probability measure $\rho := (\mu_+ + \mu_-)/(2T_0)$ on $[-1, 1]$. Let $P_s(y) \in \Q[y]$ ($s \ge 0$) be the unique monic orthogonal polynomial of degree $s$ with respect to $\rho$. Because $\rho$ is symmetric under $y \mapsto -y$, we have $P_s(-y) = (-1)^s P_s(y)$, and each $P_s$ has $s$ simple real roots in $(-1, 1)$ \cite{gautschi2004}.

\emph{Case 1: $n$ even.} Set $q(y) := P_n(y) \in \Q[y]$. Because $P_n$ is even and all its roots are simple, $q(0) \neq 0$. Let $b_1, \dots, b_n \in (-1, 1) \setminus \{0\}$ be the roots of $q$, and let $\lambda_i = \int_{-1}^1 \ell_i(y)\, d\rho(y)$ be the Gaussian quadrature weights. By standard Gaussian quadrature, $\sum_{i=1}^n \lambda_i b_i^j = m_j$ for $0 \le j \le 2n - 1$, every $\lambda_i = \int \ell_i^2\, d\rho > 0$ is nonzero, and at $j = 2n$ the quadrature error is $\int q^2\, d\rho > 0$. Setting $w_i = -\lambda_i$ gives vanishing for $0 \le j \le 2n - 1$ (hence $0 \le k \le 6n - 1$) and a nonzero entry at $j = 2n$ ($k = 6n$), requiring SW window length at least $6n + 1 = 6t - 17$.

\emph{Case 2: $n$ odd.} Because $P_n$ is odd, $P_n(0) = 0$, which would yield a singular curve $(0, 0)$. Instead, set $q(y) := P_n(y) + c P_{n-1}(y) \in \Q[y]$ for a sufficiently small nonzero rational number $c \in \Q^\times$. Since $P_n$ has $n$ simple roots in $(-1, 1)$, choosing pairwise disjoint small intervals around each root where $P_n$ changes sign shows that for sufficiently small $|c| > 0$, $q$ still has $n$ distinct real roots $b_1, \dots, b_n \in (-1, 1)$. Moreover, $P_{n-1}$ is even with simple roots, so $P_{n-1}(0) \neq 0$ and hence $q(0) = c P_{n-1}(0) \neq 0$; thus all $b_i$ are nonzero. For any polynomial $f$ of degree $\le 2n - 2$, division $f = q h + \tilde{r}$ has $\deg h \le n - 2$, so $\int q h\, d\rho = 0$ (for $n = 1$, this condition is vacuous) and the quadrature $\sum_{i=1}^n \lambda_i f(b_i) = \int f\, d\rho$ is exact up to degree $2n - 2$. At $j = 2n - 1$, evaluating on $q(y) P_{n-1}(y)$ gives quadrature error $c \int P_{n-1}^2\, d\rho \neq 0$. Moreover, evaluating on $\ell_i(y)^2$ (degree $2n - 2$) gives $\lambda_i = \int \ell_i^2\, d\rho > 0$, so every weight $w_i = -\lambda_i$ is nonzero. Thus vanishing holds for $0 \le j \le 2n - 2$ ($0 \le k \le 6n - 4$) with first nonzero entry at $j = 2n - 1$ ($k = 6n - 3$), requiring SW window length at least $6n - 2 = 6t - 20$.

\subsection{Reduction to infinitely many primes $p \equiv 1 \pmod{12}$}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:M2}]
Fix $n \ge 1$ and the algebraic data constructed above: the roots $b_1, \dots, b_n$, the weights $w_1, \dots, w_n$, a primitive $12$-th root of unity $\zeta_{12}$ (which generates $\zeta = \zeta_{12}^4$ as well), and the inverses of $b_i$, $b_i - b_\ell$ ($i < \ell$), the denominators appearing in the recurrence and weights, and the first nonzero residual at $j = 2n$ (or $2n - 1$). All these elements lie in a finite Galois number field $E / \Q$. By the primitive element theorem, after clearing a fixed integer denominator $M_0$, every element in this finite set is a polynomial in a single algebraic integer $\theta$ with minimal polynomial $f(X) \in \Z[X]$ (monic).

By Schur's elementary lemma (proved in Lemma~\ref{lem:schur} of Section~\ref{sec:m5}), the set of prime divisors of nonzero values $\{f(m) : m \in \Z\}$ is infinite. Exclude the finite set of primes dividing $6 M_0 \cdot \disc(\Phi_{12})$ together with all primes $p$ violating the safe-window condition $h + 1 \ge 6n + 1$ (explicitly excluding $p \mid 6$ ensures $\Phi_{12}(X) = X^4 - X^2 + 1$ is separable modulo $p$, so any root of $\Phi_{12}$ in $\F_p$ has exact multiplicative order $12$ and forces $12 \mid (p-1)$). For every remaining prime $p$ dividing some nonzero $f(m)$, reducing modulo a prime ideal above $p$ with residue field $\F_p$ sends $\theta \mapsto m \bmod p$, preserves $\zeta_{12}$ of exact order $12$ (hence $p \equiv 1 \pmod{12}$), preserves distinctness and nonzeroness of $b_i$, and preserves the vanishing and first nonzero column of the $g_1$-combination within the safe window. Dividing each curve's weight by $u_0(a_i, b_i) \in \F_p^\times$ yields a nontrivial linear dependence among the $t$ rows of $U_L$ over $\F_p$ up to $L = 6n$ (even $n$) or $L = 6n - 3$ (odd $n$).
\end{proof}

\subsection{Explicit flagship witness at $p = 1213$, $t = 9$}

For $n = 6$ ($t = 9$), the monic orthogonal polynomial $P_6(y)$ of $\rho$ splits completely modulo $p = 1213$ ($h = 606$, $1213 \equiv 1 \pmod{12}$) into linear factors with roots $\pm 387, \pm 394, \pm 519 \pmod{1213}$. Combining them with the cube-root-of-unity orbit $(1212, 0), (996, 0), (218, 0)$ (where $996^3 \equiv -1 \pmod{1213}$) and rescaling by $u_0^{-1}$ gives the $9$-curve witness in Table~\ref{tab:witness-1213}. Direct polynomial expansion of $Y(x) = \sum_{i=1}^9 w_i (x^3 + a_i x + b_i)^{606} \in \F_{1213}[x]$ (without using the EI recurrence) confirms
\[
  [x^{1212-k}] Y(x) \equiv 0 \pmod{1213} \quad (0 \le k \le 35), \qquad
  [x^{1176}] Y(x) \equiv 306 \pmod{1213},
\]
with $\rank(U_{36}) = 8$ and $\rank(U_{37}) = 9$. Hence $L^*_{\mathrm{SW}}(\F_{1213}, 9) \ge 37$, strictly exceeding both $3t - 1 = 26$ and $4t - 1 = 35$.

\begin{table}[ht]
\centering
\caption{Flagship short Weierstrass witness at $p = 1213$, $h = 606$, $t = 9$ ($n = 6$), achieving $L^*_{\mathrm{SW}}(\F_{1213}, 9) \ge 37$.}\label{tab:witness-1213}
\begin{tabular}{cccc}
\toprule
$(a_i, b_i) \in \F_{1213}^2$ & $u_0(a_i, b_i)$ & $u_1(a_i, b_i)$ & SW weight $w_i$ \\
\midrule
$(1212, 0),\; (996, 0),\; (218, 0)$ & $54$ & $0$ & $485$ \\
$(0, 387),\; (0, 826)$ & $17$ & $0$ & $1157$ \\
$(0, 394),\; (0, 819)$ & $50$ & $0$ & $10$ \\
$(0, 519),\; (0, 694)$ & $1196$ & $0$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Strong EI finite-field witnesses]\label{rem:ei-witnesses}
At $p = 73$, $t = 7$ ($n = 4$), the configuration $(72,0), (65,0), (9,0), (0,\pm 1), (0,\pm 7)$ attains the exact M1 extremal bound $6t - 13 = 29$ in the EI model ($\rank(M_{28}) = 13$, $\rank(M_{29}) = 14$), while its SW matrix already has full rank $7$ at $L = 13$. At $p = 937$, $t = 9$ ($n = 6$), the configuration $(936,0), (615,0), (323,0), (0,\pm 320), (0,\pm 428), (0,\pm 468)$ satisfies $\rank(M_{37}) = 17$ and $\rank(M_{38}) = 18$.
\end{remark}

\section{Exact Three-Point Classification}\label{sec:m4}

We now classify the exact geometric and short Weierstrass thresholds for $t = 3$ curves in characteristic $0$ and over every prime $p \ge 23$ (as well as $p = 19$ in the safe window).

\begin{theorem}[Exact three-point classification, M4]\label{thm:M4}
For $t = 3$ pairwise distinct smooth short Weierstrass cubics:
\begin{enumerate}[label=(\alph*)]
  \item Over $\Qbar$, $L^*_{\mathrm{EI}}(\Qbar, 3) = 11$.
  \item For every prime $p \ge 23$,
  \[
    L^*_{\mathrm{EI}}(\Fbar_p, 3) = \begin{cases}
      12 & \text{if } p = 1709, \\
      11 & \text{if } p \ge 23,\; p \neq 1709.
    \end{cases}
  \]
  At $p = 19$, the safe window has length $h + 1 = 10$, and there exists a geometric rank-drop configuration over $\Fbar_{19}$ at $L = 10$ (so no safe geometric EI length exists), while over the base field $\F_{19}$ every $3$-tuple has $\rank(M_{10}) = 6$ (and similarly over $\F_{23}$, $\rank(M_{10}) = 6$).
  \item For every prime $p \ge 23$, including $p = 1709$, $L^*_{\mathrm{SW}}(\F_p, 3) \le 11$.
\end{enumerate}
\end{theorem}

\subsection{Zero-dimensional coordinate algebra of three non-collinear points}

Work over an algebraically closed field $K$ of characteristic $0$ or $p \ge 19$ (at $p = 19$ we only use columns $k \le 9$). If three distinct smooth points $(a_i, b_i)$ are collinear, Propositions~\ref{prop:S2} and~\ref{prop:S3} give $\rank(M_8) = 6$. Assume henceforth that the three points are non-collinear. Then their coordinate algebra $\mathcal{A} = K^3$ has $K$-basis $\{1, a, b\}$. In this basis, the multiplication-by-$a$ and multiplication-by-$b$ matrices take the form
\[
  M_a = \begin{pmatrix} 0 & A & D \\ 1 & B & E \\ 0 & C & F \end{pmatrix}, \qquad
  M_b = \begin{pmatrix} 0 & D & G \\ 0 & E & H \\ 1 & F & I \end{pmatrix},
\]
where $F$ denotes the $(3,3)$-entry of $M_a$ (not a cubic polynomial). Commutativity $M_a M_b = M_b M_a$ holds if and only if
\begin{equation}\label{eq:m4-comm}
  A = EC + F^2 - BF - CI, \qquad D = CH - FE, \qquad G = E^2 + FH - HB - IE.
\end{equation}
The vector $e_1 = (1, 0, 0)^\top$ is cyclic for $(M_a, M_b)$. Whenever $C = 1$, $M_b = M_a^2 - B M_a - A I_3$, so whenever the characteristic polynomial $\chi(X) := \det(X I_3 - M_a)$ has three simple roots $x_1, x_2, x_3$, the algebra $\mathcal{A}$ corresponds bijectively to the three non-collinear points $(a_i, b_i) = (x_i, x_i^2 - B x_i - A)$ on a parabola. Smoothness of all three curves is equivalent to $\mathcal{D} := \det(4 M_a^3 + 27 M_b^2) \neq 0$.

View the weights as linear functionals $\alpha(f) = \sum_{i=1}^3 \alpha_i f(a_i, b_i)$ and $\beta(f) = \sum_{i=1}^3 \beta_i f(a_i, b_i)$ on $\mathcal{A}$. Vanishing of columns $k = 0, 1, 2, 3, 4$ forces
\[
  \alpha(1) = \beta(1) = \alpha(a) = 0, \qquad
  \beta(a) = \frac{2}{3} \alpha(b), \qquad \beta(b) = -\frac{5}{12} C \alpha(b).
\]
If $\alpha(b) = 0$, both functionals vanish identically. Thus any nontrivial left-kernel vector of $M_5$ is unique up to scaling and may be normalized to $\alpha = (0, 0, 1)$ and $\beta = (0, 2/3, -5C/12)$ in the dual basis of $\{1, a, b\}$. Evaluating the recurrence \eqref{eq:ei-recurrence} with $M_a, M_b$ applied to $e_1$ defines scalar residuals $e_k := \alpha(c_k^{(1)}) + \beta(c_k^{(0)})$ for $k \ge 5$.

\subsection{Elimination to three parameters and the $C = 0$ branch}

Imposing $e_5 = e_6 = e_7 = 0$ gives linear equations in $F, I, H$ with nonzero pivots $8/15$, $16/55$, and $-80/273$ (all invertible for $p \ge 19$), yielding uniquely
\begin{align*}
  F &= \frac{7(8B - 5C^2)}{96}, \\
  I &= \frac{1640 BC + 1225 C^3 + 11136 E}{5376}, \\
  H &= -\frac{21952 B^2 + 41056 BC^2 + 10045 C^4 + 361728 CE}{387072}.
\end{align*}
If $C = 0$, substituting these values gives $e_8 = -\frac{34}{693} B E$ and $e_9 = \frac{5(35 B^3 - 648 E^2)}{196911}$. Since $34 = 2 \cdot 17$, $693 = 3^2 \cdot 7 \cdot 11$, $35 = 5 \cdot 7$, $648 = 2^3 \cdot 3^4$, and $196911 = 3^4 \cdot 11 \cdot 13 \cdot 17$ all have prime factors at most $17$, for every $p \ge 19$ (and in characteristic $0$) the system $e_8 = e_9 = 0$ forces $B = E = 0$. Then $F = I = H = A = D = G = 0$, so $a^2 = ab = b^2 = 0$ in $\mathcal{A}$, contradicting reducedness of $\mathcal{A} = K^3$. Thus no legal three-point configuration with $C = 0$ can vanish through $k = 9$.

\subsection{Scaling to $C = 1$, resultants, and collision factor}

For $C \neq 0$, the weighted scaling $(a, b) \mapsto (\lambda^2 a, \lambda^3 b)$ rescales $C \mapsto \lambda C$ and preserves the linear dependence upon multiplying $\beta_i$ by $\lambda$. We may therefore set $C = 1$. Clearing denominators by the integers
\[
  d_8 = 9580032,\quad d_9 = 352864512,\quad d_{10} = 75720572928,\quad d_{11} = 5690998849536
\]
(every prime factor of $d_k$ is at most $2k - 1$, so each $d_k$ is invertible whenever $k$ lies in the safe window $k \le h$), we define $r_k := d_k e_k \in \Z[B, E]$. Then $r_8 = u(B) + v(B) E$, where
\[
  u(B) = -60352 B^2 - 140368 B - 35035, \qquad v(B) = -1152(408 B + 563).
\]
Direct resultant calculation gives
\[
  \Res_B(u, v) = 2^{39} \cdot 3^4 \cdot 7 \cdot 31.
\]
Hence $u = v = 0$ has no solution in characteristic $0$ or for $p \ge 19$ except at $p = 31$, $B = -1 \in \F_{31}$. At $p = 31$ and $B = -1$, direct substitution gives $r_9 \equiv 3 E^2 - 11 E - 4 \pmod{31}$ and $r_{10} \equiv 11 E^2 + 7 E - 3 \pmod{31}$ (up to nonzero scalar factors), which are coprime in $\F_{31}[E]$; thus no solution reaches $k = 10$ on the $v = 0$ branch.

When $v(B) \neq 0$, substituting $E = -u(B)/v(B)$ and clearing $v(B)^2$ yields the exact polynomial identities
\begin{equation}\label{eq:m4-PQR}
  v(B)^2 \big(r_9,\, r_{10},\, r_{11}\big)
  = (8B + 1)^2 \big(325140480\, P(B),\; 520224768\, Q(B),\; 260112384\, R(B)\big),
\end{equation}
where $P, Q, R \in \Z[B]$ are the primitive polynomials listed explicitly in Appendix~\ref{app:tables} (with $\deg P = \deg Q = 3$, $\deg R = 4$, and leading coefficient of $P$ equal to $3329280 = 2^8 \cdot 3^2 \cdot 5 \cdot 17^2$). At the common factor $B = -1/8$, direct evaluation yields
\[
  \chi(X)\big|_{B=-1/8} = \left(X + \frac{3}{16}\right)^3,
\]
which represents a triple collision and is therefore excluded. Any legal configuration with vanishing through $k = 10$ ($L = 11$ rank drop) must satisfy $P(B) = Q(B) = 0$. Computing the resultant yields
\[
  |\Res_B(P, Q)| = 2^{60} \cdot 3^6 \cdot 5^6 \cdot 7 \cdot 11^3 \cdot 17 \cdot 29 \cdot 31^4 \cdot 47 \cdot 1709.
\]
This immediately proves $L^*_{\mathrm{EI}}(\Qbar, 3) \le 11$. For $p \ge 23$, the only candidate primes dividing $\Res_B(P, Q)$ are $p \in \{29, 31, 47, 1709\}$. At $p = 31$, $\gcd(P, Q) = (B + 1)^2$, which lies on the already-excluded branch $v = 0$. For $p \in \{29, 47, 1709\}$, $\gcd(P, Q) = B - B_0$ is linear, with invariants summarized in Table~\ref{tab:m4-candidates}.

\begin{table}[ht]
\centering
\caption{Candidate common roots of $P$ and $Q$ modulo primes $p \ge 23$ ($p \neq 31$).}\label{tab:m4-candidates}
\begin{tabular}{cccccc}
\toprule
$p$ & $B_0$ & $E_0 = -u/v$ & $\disc(\chi)$ & $\mathcal{D}$ & $r_{11}$ \\
\midrule
$29$ & $11$ & $7$ & $0$ & $23$ & $5$ \\
$47$ & $40$ & $12$ & $0$ & $17$ & $30$ \\
$1709$ & $1600$ & $1241$ & $1235$ & $109$ & $445$ \\
\bottomrule
\end{tabular}
\end{table}

At $p = 29$ and $p = 47$, $\disc(\chi) \equiv 0$, so the points collide. At $p = 1709$, both $\disc(\chi) \equiv 1235 \neq 0$ and $\mathcal{D} \equiv 109 \neq 0$, while $R(1600) \not\equiv 0$ gives $r_{11} \equiv 445 \neq 0$. Thus $L = 12$ is sufficient at $p = 1709$, and $L = 11$ is sufficient for every $p \ge 23$, $p \neq 1709$.

\subsection{Lower-bound existence for characteristic $0$ and all $p \ge 19$}

To show that $P(B) = 0$ always admits a legal root (yielding vanishing through $k = 9$, hence length $\ge 11$), define the non-degeneracy polynomial
\[
  W(B) := v(B)(8B + 1)\, \num(\disc \chi)\, \num(\mathcal{D}) \in \Z[B],
\]
where $\disc \chi$ and $\mathcal{D}$ after substituting $E = -u/v$ have denominators $509607936(408B+563)^3$ and $6412351813189632(408B+563)^6$ respectively (both having constant factors supported solely on primes $< 19$). Because $\deg P = 3$ and the leading coefficient of $P$ has only prime factors $\le 17$, every root of $P$ would fail to be legal if and only if $P \mid W^3$ (accounting for potential repeated roots of $P$). Exact rational polynomial division computes
\[
  \content\big(W^3 \bmod P\big) = \frac{2^{21} \cdot 7^6 \cdot 11^4}{3^{116} \cdot 5^{70} \cdot 17^{116}}.
\]
Because the numerator and denominator have no prime factor $\ge 19$, $W^3 \bmod P$ is nonzero in characteristic $0$ and modulo every prime $p \ge 19$. Therefore $P$ always possesses at least one legal root over $\Qbar$ and over $\Fbar_p$ ($p \ge 19$), establishing $L^*_{\mathrm{EI}}(\Qbar, 3) = 11$ and $L^*_{\mathrm{EI}}(\Fbar_p, 3) \ge 11$ for all $p \ge 23$ (and no safe geometric bound at $p = 19$, where $h + 1 = 10$).

Over the base fields $\F_{19}$ and $\F_{23}$: in $\F_{19}$, $P(B)$ has no root; in $\F_{23}$, the unique root $B = 10$ gives a cubic $\chi(X)$ irreducible over $\F_{23}$. Thus no base-field rank-drop configuration exists at $L = 10$ over $\F_{19}$ or $\F_{23}$ (while length-$9$ witnesses exist, e.g., $(1,1),(5,3),(9,12)$ over $\F_{19}$ and $(0,1),(10,7),(22,0)$ over $\F_{23}$).

\subsection{The unique exception $p = 1709$ and Hasse-direction exclusion}

At $p = 1709$ ($B_0 = 1600$, $E_0 = 1241$), $\chi(X)$ splits completely over $\F_{1709}$, giving the three distinct smooth curves and EI weights in Table~\ref{tab:m4-1709}.

\begin{table}[ht]
\centering
\caption{Unique geometric $L = 11$ EI rank-drop configuration at $p = 1709$ ($h = 854$) and Hasse-direction obstruction.}\label{tab:m4-1709}
\begin{tabular}{cccccc}
\toprule
$(a_i, b_i) \in \F_{1709}^2$ & $\alpha_i$ & $\beta_i$ & $u_{0,i}$ & $u_{1,i}$ & $\alpha_i u_{1,i} + \beta_i u_{0,i}$ \\
\midrule
$(237, 1270)$ & $526$ & $186$ & $14$ & $1120$ & $410 \neq 0$ \\
$(329, 137)$ & $1250$ & $1395$ & $61$ & $1084$ & $1117 \neq 0$ \\
$(525, 895)$ & $1642$ & $128$ & $1655$ & $944$ & $1618 \neq 0$ \\
\bottomrule
\end{tabular}
\end{table}

Direct evaluation of the EI recurrence confirms vanishing for $0 \le k \le 10$, $e_{11} \equiv 473 \pmod{1709}$, and $e_{12} \equiv 161 \pmod{1709}$ (with $5690998849536 \cdot 473 \equiv 445 \equiv r_{11} \pmod{1709}$; under the alternative normalization setting $\beta_3 = 1$, $e_{11} \equiv 471 \pmod{1709}$, consistent via $128 \cdot 471 \equiv 473 \pmod{1709}$). Thus $\rank(M_{11}) = 5$ and $\rank(M_{12}) = 6$, proving $L^*_{\mathrm{EI}}(\Fbar_{1709}, 3) = 12$.

However, all three Hasse-direction tests $\alpha_i u_{1,i} + \beta_i u_{0,i}$ evaluate to $410, 1117, 1618 \not\equiv 0 \pmod{1709}$. Because $\ker M_5$ is at most one-dimensional and the configuration of Table~\ref{tab:m4-1709} is unique up to permutation and weighted scaling $(a, b) \mapsto (\lambda^2 a, \lambda^3 b)$ (under which $(u_0, u_1) \mapsto (\lambda^h u_0, \lambda^{h+1} u_1)$ and $(\alpha, \beta) \mapsto (\alpha, \lambda \beta)$, preserving the nonvanishing of $\alpha u_1 + \beta u_0$), no Hasse-compatible left-kernel vector exists at $L = 11$. By Proposition~\ref{prop:R1}(c), $L^*_{\mathrm{SW}}(\F_{1709}, 3) \le 11$, completing the proof of Theorem~\ref{thm:M4}.

\section{Positive-Characteristic Transfer and Bad Primes}\label{sec:m5}

In this section we prove Theorem~\ref{thm:M5}, characterizing the exact set of bad primes for any fixed $(t, L)$ via an elimination ideal and establishing the equivalence between characteristic-$0$ geometric full rank and large-$p$ base-field full rank.

\subsection{The geometric degeneration ideal}

Fix integers $t \ge 1$ and $L \ge 1$. Set
\[
  D_L := 2 \prod_{j=0}^{L-1} |1 - 2j|, \qquad S := \Z[1/D_L].
\]
Every prime $p > 3$ satisfying the safe-window condition $L \le h + 1$ automatically satisfies $p \nmid D_L$. All entries of the $2t \times L$ universal EI matrix $M_L$ belong to $S[\mathbf{a}, \mathbf{b}]$, where $\mathbf{a} = (a_1, \dots, a_t)$ and $\mathbf{b} = (b_1, \dots, b_t)$. Let $I_{2t}(M_L) \subseteq S[\mathbf{a}, \mathbf{b}]$ denote the ideal generated by all $2t \times 2t$ minors of $M_L$ (taken to be $(0)$ if $L < 2t$). Introduce auxiliary indeterminates $z, w$ and define
\[
  G(z) := \prod_{i=1}^t (4a_i^3 + 27b_i^2) \prod_{1 \le i < j \le t} \big((a_i - a_j) + z(b_i - b_j)\big),
\]
together with the ideal and quotient ring
\[
  I := I_{2t}(M_L) + (w G(z) - 1) \subseteq S[\mathbf{a}, \mathbf{b}, z, w], \qquad
  \mathcal{B} := S[\mathbf{a}, \mathbf{b}, z, w] / I.
\]
Over any algebraically closed field $K$ in which $D_L \in K^\times$, there exist $z, w \in K$ satisfying $w G(z) = 1$ if and only if every cubic $F_i$ is smooth and all $t$ pairs $(a_i, b_i)$ are pairwise distinct (while permitting distinct cubics to share roots). Since $S$ is a principal ideal domain, there is a unique integer $d \ge 0$ having no prime factors dividing $D_L$ such that
\[
  I \cap S = (d).
\]

\begin{lemma}[Schur's elementary prime-divisor lemma]\label{lem:schur}
Let $f(X) \in \Z[X]$ be a nonconstant polynomial. Then the set of primes dividing some nonzero value $f(m)$ ($m \in \Z$) is infinite.
\end{lemma}

\begin{proof}
Suppose for contradiction that only finitely many primes divide nonzero values of $f(m)$, and let $M$ be their product. Choose $a \in \Z$ with $c := f(a) \neq 0$. Expanding $f(a + c M k)$ in powers of $c M k$ yields $f(a + c M k) / c \equiv 1 \pmod{M}$ for every $k \in \Z$. Because $f$ is nonconstant, $|f(a + c M k) / c| > 1$ for sufficiently large $|k|$, so it must possess a prime divisor not dividing $M$, a contradiction.
\end{proof}

\begin{theorem}[Positive-characteristic transfer and bad primes, M5]\label{thm:M5}
Fix integers $t \ge 1$ and $L \ge 1$, and let $I \cap S = (d)$ be as above.
\begin{enumerate}[label=(\alph*)]
  \item $L^*_{\mathrm{EI}}(\Qbar, t) \le L$ (geometric characteristic-$0$ full rank) holds if and only if $d > 0$.
  \item When $d > 0$, a safe prime $p$ ($p \nmid D_L$) admits a geometric rank-drop configuration over $\Fbar_p$ at window length $L$ if and only if $p \mid d$.
  \item The following three conditions are equivalent for fixed $(t, L)$:
  \begin{enumerate}[label=(\roman*)]
    \item $L^*_{\mathrm{EI}}(\Qbar, t) \le L$;
    \item $L^*_{\mathrm{EI}}(\Fbar_p, t) \le L$ for all sufficiently large primes $p$;
    \item $L^*_{\mathrm{EI}}(\F_p, t) \le L$ for all sufficiently large primes $p$.
  \end{enumerate}
  \item Consequently, for every fixed $t \ge 1$,
  \[
    \lim_{p \to \infty} L^*_{\mathrm{EI}}(\Fbar_p, t) = \limsup_{p \to \infty} L^*_{\mathrm{EI}}(\F_p, t) = L^*_{\mathrm{EI}}(\Qbar, t).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Proof of (a).} By Hilbert's Nullstellensatz \cite{stacks-project}, $I$ has no common zero in $\Qbar^{2t+2}$ if and only if $1 \in I \cdot \Q[\mathbf{a}, \mathbf{b}, z, w]$. Clearing denominators shows that this is equivalent to $I \cap S \neq (0)$, i.e., $d > 0$.

\emph{Proof of (b).} Assume $d > 0$ and let $p \nmid D_L$. If $p \nmid d$, then $d$ is a unit modulo $p$, so $I \cdot \Fbar_p[\mathbf{a}, \mathbf{b}, z, w] = (1)$ and no geometric rank-drop configuration exists over $\Fbar_p$. Conversely, if $p \mid d$ and $I$ became the unit ideal modulo $p$, then $1 \in I + (p)$ in $S[\mathbf{a}, \mathbf{b}, z, w]$, meaning $p$ is a unit in $\mathcal{B}$. Multiplying a relation $1 \equiv p g \pmod{I}$ by $d/p \in S$ yields $d/p \equiv d g \equiv 0 \pmod{I}$, so $d/p \in I \cap S = (d)$, a contradiction. Hence $I \cdot \Fbar_p[\mathbf{a}, \mathbf{b}, z, w] \neq (1)$, and Hilbert's Nullstellensatz yields a geometric rank-drop configuration over $\Fbar_p$.

\emph{Proof of (c) and (d).} Implications (i) $\implies$ (ii) $\implies$ (iii) follow immediately from (a) and (b) since $d > 0$ has only finitely many prime divisors. To prove (iii) $\implies$ (i), suppose (i) fails, so $I$ has a zero in $\Qbar^{2t+2}$. By the primitive element theorem, all coordinates of this zero together with all required denominators and inverses of $4a_i^3 + 27b_i^2$, $a_i - a_j + z(b_i - b_j)$, and a nonzero kernel entry can be expressed as polynomials in a single algebraic integer $\theta$ with monic minimal polynomial $f(X) \in \Z[X]$, after clearing a fixed integer denominator $M_0$. By Lemma~\ref{lem:schur}, there exist infinitely many primes $p \nmid D_L M_0$ dividing some nonzero value $f(m)$. For each such prime, mapping $\theta \mapsto m \bmod p$ produces a valid rank-drop configuration over the base field $\F_p$, contradicting (iii).

Finally, by Theorem~\ref{thm:M3b}, $L_0 := L^*_{\mathrm{EI}}(\Qbar, t)$ is finite ($\le 2t^2 - t + 1$). Applying (c) at $L = L_0$ shows $L^*_{\mathrm{EI}}(\F_p, t) \le L^*_{\mathrm{EI}}(\Fbar_p, t) \le L_0$ for all sufficiently large $p$, while applying (c) at $L = L_0 - 1$ shows $L^*_{\mathrm{EI}}(\Fbar_p, t) \ge L_0$ for all sufficiently large $p$ and $L^*_{\mathrm{EI}}(\F_p, t) \ge L_0$ for infinitely many $p$. This proves (d).
\end{proof}

\begin{remark}[Computability and non-transferability to SW]\label{rem:m5-comp}
When $d > 0$, searching for a Nullstellensatz certificate $1 = \sum U_j f_j$ over $\Q$ (via Gr\"obner bases or degree-bounded linear algebra) terminates and produces a nonzero integer multiple $D$ of $d$; checking whether $1 \in I \bmod p$ for each prime $p \mid D$ determines the exact bad-prime set without computing the multiplicity of $d$. For the two-axis family $\mathcal{S}_n$ of Theorem~\ref{thm:M1}, an explicit computable transfer certificate is obtained directly from the homogeneous resultants $\Res(f, g)$ of $f = \det H(U, V)$ and $g = \det J(U, V)$ for $d = 5, 7$, together with $\Res_U(f(U, 1), v_0 v_n \disc(q))$ for attainment (where $v = \adj(H) e_n$ and $q(X) = \sum_{i=0}^n v_i X^i$). In contrast, the Hasse direction $(u_{0,i}, -u_{1,i})$ depends on $p$ rather than coming from a fixed characteristic-$0$ algebraic equation, so Theorem~\ref{thm:M5} does not yield a converse transfer equivalence for $L^*_{\mathrm{SW}}(\F_p, t)$.
\end{remark}

\section{Computational Certificates and Reproducibility}\label{sec:comp}

All symbolic identities, resultant factorizations, rational Hankel computations, and finite-field witnesses in Theorems~\ref{thm:M1}--\ref{thm:M4} and Appendix~\ref{app:z1} have been verified by two independent computational suites included in the companion reproducibility package.

\subsection{Dual-provenance Python verification}
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Original symbolic and finite-field suite (\texttt{src/astra/}).} Five scripts (\texttt{verify\_encoding.py}, \texttt{verify\_moments.py}, \texttt{verify\_three.py}, \texttt{verify\_finite.py}, and \texttt{verify\_integer.py}) generate five JSON certificates (\texttt{encoding.json}, \texttt{moments.json}, \texttt{three.json}, \texttt{finite.json}, \texttt{integer.json}). Note that \texttt{verify\_finite.py} and \texttt{verify\_integer.py} are pure-Python (zero external dependencies), while the first three scripts use SymPy for symbolic algebra.
  \item \textbf{Independent zero-dependency audit suite (\texttt{src/gemini/}).} Five standalone pure-Python scripts (\texttt{audit\_task1\_and\_m1m2.py}, \texttt{audit\_m4\_three\_points.py}, \texttt{audit\_m3\_m4\_extra.py}, \texttt{audit\_part4\_m1\_check.py}, and \texttt{audit\_part4\_m4\_z1.py}) re-derive every finite-field witness from direct polynomial expansion $(x^3+ax+b)^h$ (without using the EI recurrence), rebuild the entire three-point elimination $e_5, \dots, e_{11}$, $(u, v)$, $(P, Q, R)$, Sylvester resultants, $\content(W^3 \bmod P)$, M1 Hankel determinants $\det H_1, \dots, \det H_6$ and $\det J_1, \dots, \det J_6$, orthogonal polynomials $P_6 \bmod 1213$, and the Z1 counterexample and patch using only Python's standard \texttt{fractions.Fraction} and integer arithmetic.
\end{enumerate}
Every verified invariant matches between the two suites (including the normalization relation $128 \cdot 471 \equiv 473 \pmod{1709}$ at $p = 1709$). A single entry point \texttt{src/verify\_all.py} runs all zero-dependency verifiers automatically and optionally invokes the SymPy-dependent scripts when SymPy is installed.

\subsection{Scope of partial Lean~4 formalization}
The companion directory \texttt{lean/} contains a self-contained Lean~4 project (\texttt{Round34Audit}, compiled with Lean~4.37.0-rc1 and zero external dependencies, without Mathlib) containing $26$ pure-kernel theorems audited by \texttt{AxiomAudit.lean} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. To maintain strict transparency, we distinguish clearly between what is formalized in Lean~4 and what relies on paper proofs and Python symbolic verification:
\begin{itemize}
  \item \textbf{Formalized in Lean~4 ($26$ theorems):} all universally quantified natural-number degree, codimension, and safe-window inequalities in Theorems~\ref{thm:M1}--\ref{thm:M3b} and Appendix~\ref{app:z1} ($13$ theorems in \texttt{CoreBounds}); the Z1 counterexample at $p = 7$ and polynomial-quotient patch annihilator ($3$ theorems in \texttt{Z1Counterexample}); the M4 resultant and content factorizations, $p = 1709$ common-root and Hasse-obstruction checks, and pure-kernel EI recurrence verification of $k = 0, \dots, 10$ vanishing and $k = 11$ equaling $473$ ($7$ theorems in \texttt{M4Certificates}); and pure-kernel EI recurrence verification of the flagship witness $p = 1213, t = 9$ ($k = 0, \dots, 35$ vanishing, $k = 36$ equaling $306$) and the $p = 73, t = 7$ M1 witness ($3$ theorems in \texttt{M2Witness1213}).
  \item \textbf{Not formalized in Lean~4 (proved in Sections~\ref{sec:prelim}--\ref{sec:m5} and verified symbolically in Python):} the Mellin infinite-product measure construction and general signed Gaussian quadrature (Theorem~\ref{thm:M1}), general number-field reduction via Schur's lemma (Theorem~\ref{thm:M2}), multi-square-root Galois projection and algebraic independence (Theorem~\ref{thm:M3a}), general-$t$ local pole cancellation and Cramer bounds (Theorem~\ref{thm:M3b}), multivariate symbolic derivation of $(P, Q, R)$ (Theorem~\ref{thm:M4}), and Hilbert Nullstellensatz transfer (Theorem~\ref{thm:M5}).
\end{itemize}
The complete inventory of the $26$ Lean~4 theorems is listed in Appendix~\ref{app:tables}.

\section{Limitations and Open Problems}\label{sec:open}

We conclude by recording the principal limitations of our results and the concrete open problems that remain.

\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Linear versus quadratic asymptotic growth.} Theorems~\ref{thm:M2} and~\ref{thm:M3b} establish the asymptotic bracket
  \[
    6t - 17 \le L^*_{\mathrm{SW}}(\F_p, t) \le L^*_{\mathrm{EI}}(\F_p, t) \le 2t^2 - t + 1
  \]
  (for infinitely many $p \equiv 1 \pmod{12}$ on the left, and all $p \ge 4t^2 - 2t + 1$ on the right). Whether $L^*_{\mathrm{EI}}(\Qbar, t)$ grows linearly in $t$, subquadratically, or quadratically remains open. In Theorem~\ref{thm:M3b}, the single inhomogeneous-column encoding clears poles of order $t$ at each of the $t$ cubics (contributing degree $3t^2$), while the homogeneous submatrix vanishes at $\infty$ to order $T + S_t = t^2 + t - 1$; their difference $2t^2 - t + 1$ is intrinsically $\Theta(t^2)$. Similarly, the polynomial-quotient differential operator patch in Appendix~\ref{app:z1} guarantees an annihilator of order at most $6t - 3$, but provides no $o(t^2)$ uniform bound on the largest negative integer root of its indicial polynomial at $\infty$.

  \item \textbf{General two-axis allocations outside $\mathcal{S}_n$.} Theorem~\ref{thm:M1} determines the exact geometric EI threshold $6t - 13$ on the orbit family $\mathcal{S}_n$ (three cube-root-of-unity points on $b = 0$ and $n = t - 3$ points on $a = 0$). It remains open whether arbitrary allocations $(k_a, k_b)$ on $\{ab = 0\}$ with $k_a \ge 4$ non-orbit points can exceed $6t - 13$.

  \item \textbf{Exact four-point classification and prime thresholds.} For $t = 3$, Theorem~\ref{thm:M4} shows $L^*_{\mathrm{EI}}(\Qbar, 3) = 11$ with unique large bad prime $p = 1709$. For $t = 4$, Theorem~\ref{thm:M1} gives $L^*_{\mathrm{EI}}(\Qbar, 4) \ge 11$, while Theorem~\ref{thm:M3b} gives $L^*_{\mathrm{EI}}(\Qbar, 4) \le 29$. Determining $L^*_{\mathrm{EI}}(\Qbar, 4)$ and understanding how the largest bad prime in Theorem~\ref{thm:M5} grows with $t$ are open computational-algebraic problems.

  \item \textbf{Non-implication for ECDLP.} As noted in Section~\ref{sec:intro}, all results in this paper analyze linear independence of polynomial coefficients across distinct elliptic curves. All points on a single elliptic curve share the same parameters $(a, b)$ and Hasse polynomial $F_{a,b}^h$; accordingly, these theorems have no algorithmic or complexity-theoretic consequences for the elliptic curve discrete logarithm problem.
\end{enumerate}

\section*{Declaration of Generative AI and AI-Assisted Technologies in the Research and Writing Process}\label{sec:ai}

During the preparation of this work, the sole human author (Chi-Hsien Hsieh) directed the research program, set the mathematical objectives and verification standards, and coordinated three AI systems in distinct, non-authorial roles:
\begin{itemize}
  \item \textbf{GPT-6.2} assisted with research planning, proof auditing, and editorial scoping;
  \item \textbf{Astra} generated candidate proof drafts, symbolic elimination routines, and initial verification scripts for Theorems~\ref{thm:M1}--\ref{thm:M5};
  \item \textbf{Gemini} performed independent adversarial proof auditing, wrote independent zero-dependency Python verification scripts, constructed the $26$-theorem partial Lean~4 formalization, and assisted with LaTeX manuscript preparation and reproducibility packaging.
\end{itemize}
In accordance with Committee on Publication Ethics (COPE) guidelines and publisher policies on authorship and AI tools, no AI system is listed as a co-author. After using these tools, the human author reviewed, verified, and edited the content as needed and takes full responsibility for the mathematical accuracy, originality disclosures, and integrity of the publication.

\bibliographystyle{amsplain}
\bibliography{references}

\appendix
\section{Counterexample and Polynomial-Quotient Patch for Differential-Operator Annihilators}\label{app:z1}

An earlier approach (designated Z1 in internal research notes) attempted to derive a linear window bound by constructing a differential operator $D = \sum_{j=0}^k Q_j(x) \partial_x^j$ ($\deg Q_j \le j$) annihilating $F_i(x)^h$ for all $1 \le i \le t$, and claiming that any such operator automatically annihilates the EI series $g_{i,m}$ (or their safe-window truncations) by right-dividing $D$ by $L_{F_i}$ with rational coefficients. We record a minimal counterexample to that claim together with a direct polynomial-quotient patch.

\begin{proposition}[Counterexample at $t = 1$, $p = 7$]\label{prop:z1-cex}
Let $t = 1$, $p = 7$, $h = 3$, $F(x) = x^3 + 1 \in \F_7[x]$, and $\theta = x \partial_x$. Define the fourth-order operator
\[
  D := \theta(\theta - 3)(\theta - 6)(\theta - 2).
\]
Then $D$ has order $4 \le 6t = 6 < p$, satisfies $\deg Q_j \le j$, and annihilates $F(x)^3 = x^9 + 3x^6 + 3x^3 + 1$ identically over $\F_7$. Nevertheless, $D$ fails to annihilate the safe-window EI series $g_0(x) = -x^{-2} + O(x^{-5})$:
\[
  D(-x^{-2}) \equiv 2 x^{-2} \not\equiv 0 \pmod{7}.
\]
\end{proposition}

\begin{proof}
Since $\theta(x^n) = n x^n$, the operator $D$ annihilates $x^n$ whenever $n \equiv 0, 2, 3, 6 \pmod{7}$. The exponents appearing in $F(x)^3 = x^9 + 3x^6 + 3x^3 + 1$ are $9 \equiv 2$, $6$, $3$, and $0 \pmod{7}$, so $D(F^3) = 0$ in $\F_7[x]$. On the other hand, for $n = -2 \equiv 5 \pmod{7}$,
\[
  (-2)(-2-3)(-2-6)(-2-2) = (-2)(-5)(-8)(-4) = 320 \equiv 5 \pmod{7},
\]
so $D(-x^{-2}) = -5 x^{-2} \equiv 2 x^{-2} \not\equiv 0 \pmod{7}$. The gap in the original argument is that a nonzero rational-coefficient differential operator with negative degree shift at $\infty$ need not annihilate $1$ and $x$.
\end{proof}

\begin{proposition}[Polynomial-quotient patch]\label{prop:z1-patch}
Over a field $K$ of characteristic $0$ or $p > 3$, let $V_k := \{\sum_{j=0}^k Q_j(x) \partial_x^j : \deg Q_j \le j\}$ for $k \ge 2$ ($\dim V_k = \frac{(k+1)(k+2)}{2}$). For each smooth cubic $F_i$ ($1 \le i \le t$), let $W_{k,i} := \{R L_{F_i} : R = \sum_{j=0}^{k-1} R_j(x) \partial_x^j,\; \deg R_j \le j - 2\}$ (taking $R_0 = R_1 = 0$). Then:
\begin{enumerate}[label=(\alph*)]
  \item $W_{k,i} \subseteq V_k$ has codimension $3k$ in $V_k$.
  \item The intersection $\bigcap_{i=1}^t W_{k,i}$ has dimension at least $\frac{(k+1)(k+2)}{2} - 3kt$. In particular, for $k = 6t - 3$ this lower bound equals $1$ (and at $k = 6t$ it equals $9t + 1$).
  \item Every operator $D \in \bigcap_{i=1}^t W_{k,i}$ satisfies $D(F_i^h) = 0$ in characteristic $p$, annihilates the full EI series $g_{i,m}$ in characteristic $0$, and annihilates the safe-window truncation of $g_{i,m}$ in characteristic $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $R = \sum_{j=2}^{k-1} R_j \partial_x^j$ with $\deg R_j \le j - 2$, multiplying on the right by $L_{F_i} = 2F_i \partial_x + F_i'$ yields an operator $\sum_{\ell=0}^k Q_\ell \partial_x^\ell$ with $\deg Q_\ell \le \ell$ (since $\deg F_i = 3$ and $(j - 2) + 3 = j + 1$). Hence $W_{k,i} \subseteq V_k$. Because the leading symbol of $R L_{F_i}$ is $2 F_i R_{\mathrm{top}} \neq 0$, the map $R \mapsto R L_{F_i}$ is injective, so $\dim W_{k,i} = \sum_{j=2}^{k-1} (j - 1) = \frac{(k-2)(k-1)}{2}$. Therefore
\[
  \operatorname{codim}_{V_k}(W_{k,i}) = \frac{(k+1)(k+2)}{2} - \frac{(k-2)(k-1)}{2} = 3k.
\]
Intersecting $t$ subspaces of codimension $3k$ in $V_k$ yields $\dim \bigcap_{i=1}^t W_{k,i} \ge \frac{(k+1)(k+2)}{2} - 3kt$; at $k = 6t - 3$, $\frac{(6t-2)(6t-1)}{2} - 3t(6t-3) = (3t-1)(6t-1) - 18t^2 + 9t = 1$. Finally, every $R = \sum_{j=2}^{k-1} R_j \partial_x^j$ annihilates $1$ and $x$, so $D(g_{i,m}) = R(L_{F_i}(g_{i,m})) = R(x^m) = 0$ in characteristic $0$, $D(F_i^h) = R(L_{F_i}(F_i^h)) = R(0) = 0$ in characteristic $p$, and for any safe-window truncation $y_{i,m}$ ($L_{F_i}(y_{i,m}) - x^m = O(x^{1-L})$), $R$ shifts degree by at most $-2$ and therefore preserves safe-window annihilation.
\end{proof}

\section{Explicit Polynomial Coefficients and Verification Tables}\label{app:tables}

\subsection{Explicit three-point elimination polynomials (Theorem~\ref{thm:M4})}

For $C = 1$ in Section~\ref{sec:m4}, the polynomials $P(B), Q(B), R(B) \in \Z[B]$ appearing in \eqref{eq:m4-PQR} are:
\begin{align*}
  P(B) &= 3329280 B^3 + 14768128 B^2 + 18819172 B + 6256915, \\
  Q(B) &= 104770048 B^3 + 578258880 B^2 + 810467832 B + 297736565, \\
  R(B) &= -101444493312 B^4 - 429168962048 B^3 - 463235727168 B^2 \\
       &\quad - 39581454360 B + 53180894375.
\end{align*}
Their resultant and non-degeneracy content factorizations are:
\begin{align*}
  \Res_B(u, v) &= 2^{39} \cdot 3^4 \cdot 7 \cdot 31, \\
  |\Res_B(P, Q)| &= 2^{60} \cdot 3^6 \cdot 5^6 \cdot 7 \cdot 11^3 \cdot 17 \cdot 29 \cdot 31^4 \cdot 47 \cdot 1709, \\
  \content\big(W^3 \bmod P\big) &= \frac{2^{21} \cdot 7^6 \cdot 11^4}{3^{116} \cdot 5^{70} \cdot 17^{116}}.
\end{align*}

\subsection{Summary of finite-field witnesses}

Table~\ref{tab:all-witnesses} collects the principal finite-field witnesses verified independently by direct polynomial expansion and the EI recurrence.

\begin{table}[ht]
\centering
\caption{Summary of independently verified finite-field witnesses.}\label{tab:all-witnesses}
\begin{tabular}{cccccl}
\toprule
$p$ & $t$ & Model & Ranks & Witness bound & Configuration family \\
\midrule
$19$ & $3$ & EI ($\F_{19}$) & $5, 6$ at $L = 8, 9$ & $L^*_{\mathrm{EI}}(\F_{19}, 3) \ge 9$ & $(1,1),(5,3),(9,12)$ \\
$23$ & $3$ & EI ($\F_{23}$) & $5, 6$ at $L = 8, 9$ & $L^*_{\mathrm{EI}}(\F_{23}, 3) \ge 9$ & $(0,1),(10,7),(22,0)$ \\
$73$ & $7$ & EI ($\mathcal{S}_4$) & $13, 14$ at $L = 28, 29$ & $L = 29 = 6t - 13$ & $(72,0),(65,0),(9,0),(0,\pm 1),(0,\pm 7)$ \\
$937$ & $9$ & EI ($\mathcal{S}_6$) & $17, 18$ at $L = 37, 38$ & $L = 38$ & $(936,0),(615,0),(323,0),(0,\pm 320,\pm 428,\pm 468)$ \\
$1213$ & $9$ & SW ($\mathcal{S}_6$) & $8, 9$ at $L = 36, 37$ & $L^*_{\mathrm{SW}}(\F_{1213}, 9) \ge 37$ & Table~\ref{tab:witness-1213} \\
$1709$ & $3$ & EI ($\F_{1709}$) & $5, 6$ at $L = 11, 12$ & $L^*_{\mathrm{EI}}(\Fbar_{1709}, 3) = 12$ & Table~\ref{tab:m4-1709} (SW $\le 11$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Inventory of partial Lean~4 formalization}

Table~\ref{tab:lean-inventory} lists the $26$ theorems verified in Lean~4.37.0-rc1 (\texttt{lean/Round34Audit/}) with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms.

\begin{table}[ht]
\centering
\caption{Inventory of the $26$ pure-kernel theorems in \texttt{Round34Audit} (Lean~4.37.0-rc1).}\label{tab:lean-inventory}
\begin{tabular}{llcl}
\toprule
Module & Count & Axioms & Scope \\
\midrule
\texttt{CoreBounds} & $13$ & Standard Lean & M1/M2/M3/Z1 universal $\N$-inequalities \\
\texttt{Z1Counterexample} & $3$ & None & $p = 7$ counterexample \& $\partial^2 L_1$ patch \\
\texttt{M4Certificates} & $7$ & None / Standard & Resultants, content, $p = 1709$ EI \& Hasse \\
\texttt{M2Witness1213} & $3$ & None / Standard & $p = 1213$ ($t = 9$) \& $p = 73$ ($t = 7$) EI kernels \\
\bottomrule
\end{tabular}
\end{table}

\end{document}